\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Lower-order terms in shifted divisor sums and products in arithmetic progressions},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}

\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\cM}{\mathcal M}

\newcommand{\cI}{\mathcal I}

\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}
\newcommand{\cP}{\mathcal P}
\newcommand{\cB}{\mathcal B}

\newcommand{\cH}{\mathcal H}
\newcommand{\cS}{\mathcal S}

\newcommand{\vp}{\varphi}
\newcommand{\vt}{\vartheta}

\newcommand{\topr}{P^+}
\newcommand{\lowp}{P^-}
\newcommand{\fM}{\mathfrak M}
\newcommand{\ba}{\boldsymbol{\alpha}}
\newcommand{\bb}{\boldsymbol{\beta}}

\newcommand{\li}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\sh}{\mathord\sim}

\makeatletter
\renewcommand*\l@section{\vskip3.1pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Lower-order terms in shifted divisor sums\\[3pt]
and products in arithmetic progressions\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $d_k$ count ordered factorizations into $k$ positive integers.
For fixed $k,l\ge2$ and $0<|h|\le(\log x)^B$ we evaluate
$\sum d_k(n)d_l(n+h)$ over $1\le n\le x$, $n+h\ge1$,
up to an error $O(x(\log x)^{(k+l)/2-2+\eps})$.
This gives the highest $\lceil(k+l)/2\rceil$ coefficients of the
conjectural polynomial. For $k=l=3$ these are the coefficients
of degrees four, three and two. The formula allows separate
complex powers on the factors with imaginary parts up to
$x^{1/(100\max(k,l))}$ and real parts of order $1/\log x$.

Let $Q\le x^{1-\delta}$ and $A>0$. Outside
$O_A(Q(\log x)^{-A})$ moduli $q$ in $(Q,2Q]$, we obtain
a relative error $O((\log x)^{-(k+1)/2+\eps})$ for $d_k$
in the class of $h$ modulo $q$. This holds simultaneously
for all such $h$ coprime to $q$ and all intervals of length
at least $x(\log x)^{-B}$ in $(x,2x]$. We give a related
result for products of intervals.

We use the determinant estimates in Hughes's work on
two-point Chowla. Computing the major arcs before imposing
cancellation on the coefficients gives a projection in Ramanujan
sums. This allows either of two shifted integers to supply the
prime factors needed by the graph argument.
\end{abstract}
\tableofcontents
\clearpage
\section{How many terms can one recover?}\label{sec:terms}

The integers $n$ and $n+1$ cannot both be even. In a count of
ordered factorizations into three factors, how much does this
single restriction cost? Averaging the contribution of the
powers of $2$ to $d_3(n)$ gives
\[
  \frac12\sum_{j\ge0}\binom{j+2}{2}2^{-j}=4.
\]
Write $F(n)=d_3(2^{v_2(n)})$. Exactly one of $F(n),F(n+1)$
equals $1$. Thus $F(n)F(n+1)=F(n)+F(n+1)-1$ has mean $7$.
The factor at $2$ in the leading constant is $7/16$.
At a prime $p$ the calculation gives $1-(2/p-1/p^2)^2$.
It predicts the coefficient of $(\log x)^4$ in
\[
                  \frac1x\sum_{n\le x}d_3(n)d_3(n+1).
\]
To find the next two coefficients we will have to follow the
sizes of the factors through the same local calculation.

Write $L=\log x$ and use natural logarithms throughout. For positive
integers $k,l$ and a nonzero integer $h$ put
\[
 D_{k,l}(x,h)=\sum_{\substack{1\le n\le x\\n+h\ge1}}
                          d_k(n)d_l(n+h).
\]
Given $\e(t)=\exp(2\pi\li t)$, let
$c_q(n)=\sum_{b\bmod q,\ (b,q)=1}\e(bn/q)$.
To retain the dependence on size, define $G_k$ by
\begin{equation}\label{eq:Gintro}
 \zeta(s)^k G_k(q,s)=
 \sum_{n\ge1}\frac{d_k(n)}{n^s}\frac{c_q(n)}{\vp(q)}
                  \qquad(\Re s>1).
\end{equation}
For each $q$ this gives a Dirichlet polynomial $G_k(q,s)$.
Set
\begin{align}
 H_{k,l,h}(z,w)
 &=\frac{(z\zeta(1+z))^k(w\zeta(1+w))^l}{1+z+w}
    \sum_{q\ge1} c_q(h)G_k(q,1+z)G_l(q,1+w),\label{eq:Hfun}\\
 P_{k,l,h}(u)
 &=[z^{k-1}w^{l-1}]\,H_{k,l,h}(z,w)\exp((z+w)u).
                                                    \label{eq:Pmain}
\end{align}
The brackets extract a Taylor coefficient. We prove local normal
convergence in Section~\ref{sec:exponents}.

\begin{thm}\label{th:poly}
Let $k,l\ge2$ be fixed integers and let $B,\eps>0$.
Uniformly for $1\le |h|\le L^B$,
\begin{equation}\label{eq:additive}
 D_{k,l}(x,h)=xP_{k,l,h}(L)
               +O_{k,l,B,\eps}\big(xL^{(k+l)/2-2+\eps}\big).
\end{equation}
\end{thm}

For fixed $h$ the polynomial has degree $k+l-2$.
The powers above the error have integer degrees $j>(k+l)/2-2$.
For $k=l=3$, write $C_{ij}=[z^iw^j]H_{3,3,h}(z,w)$.
By symmetry, \eqref{eq:additive} reads
\begin{equation}\label{eq:three}
 \frac{D_{3,3}(x,h)}x=
 \frac{C_{00}}4 L^4+C_{10}L^3+(C_{20}+C_{11})L^2
                      +O_{B,\eps}(L^{1+\eps}).
\end{equation}
For $h=1$ the three coefficients are approximately
$0.05444468$, $0.71011393$ and $2.02119606$, respectively.
They agree with the corresponding entries of Nguyen
\cite[(1.9)]{Nguyen}. The linear and constant terms are below
the precision of \eqref{eq:three}.

\subsect{Earlier work}
Ng and Thom \cite[Conjecture 2.2]{NT} give the predicted
polynomial with a power-saving error. Section~\ref{sec:residues}
identifies their normalization in \eqref{eq:Hfun}.
When one of $k,l$ equals two, considerably sharper estimates
are available. See \cite[\S1.1]{Walsh} for the history,
Drappeau \cite[Theorem 1.5]{Drappeau} for the shift one,
and Topacogullari \cite[Theorem 1.1]{Topa} for a power saving
uniform in a range of shifts when the other order is at least
four. Matom\"aki, Radziwi\l\l\
and Tao \cite{MRT} studied the leading asymptotic for almost all
shifts, including short ranges of shifts.

For arbitrary fixed $k,l\ge3$ and every fixed nonzero $h$,
Walsh \cite[Theorem 1.1]{Walsh} proved the leading asymptotic.
His discussion in \cite[\S1.2.4]{Walsh} explicitly suggests a
refinement to the polynomial with error
$O_\eps(xL^{\max(k,l)-2+\eps})$, and a range of shifts up to
$x^{1-\eps}$. The error in Theorem~\ref{th:poly} has the exponent
he suggests when $k=l$ and a smaller exponent by $|k-l|/2$
when $k\ne l$. Our uniformity in $h$ is limited to powers of $L$.

The case of separate complex powers on the factors is
Theorem~\ref{th:complex} below. For three factors on each
side and $h=1$, Hamieh and Vo \cite[Theorem 1.2]{HV} obtain a
power-saving error under a hypothesis on distribution in
progressions. We allow coincident powers in a narrower strip
of real parts and give an absolute logarithmic estimate.
In the higher-order Titchmarsh problem on shifted primes,
Hu, L\"u, Wang and Wu \cite[Theorem 1.1]{HLWW} give the leading
asymptotic. Hughes \cite[Corollary 6]{Hughes} determines the top
$\lceil k/2\rceil$ coefficients in the sum of
$(\log p)d_k(p+h)$ over primes $p\le x$. The precision obtained
here for two divisor functions reflects the availability of
prime factors on both sides.
For sums over $m+n=N$ with a large target $N$, see the
separate problem considered by Karalis and Cleveland \cite{KCT}.

\section{Products in a prescribed residue class}\label{sec:classes}

The same argument compares one divisor sum with an arbitrary
linear combination of congruences. We state three consequences.
The distinction between averaging a discrepancy and discarding
a set of exceptional moduli matters in the third one.

Write $r\sh R$ for $R<r\le2R$, let $q$ denote a positive integer,
and write $\sum_{q\sh Q}^*$ for the restriction $(q,a)=1$ when
the representative is $a$. For an interval $J$ put
\[
  E_J(F;q,a)=\sum_{n\in J}F(n)
       \left(\ind_{n\equiv a\bmod q}
                  -\frac{\ind_{(n,q)=1}}{\vp(q)}\right).
\]
Throughout the section fix $B,\eps>0$, $0<\delta<1/2$ and an integer
$k\ge1$. Take $1/2\le Q\le x^{1-\delta}$ and $1\le |a|\le L^B$.
The implied constants may depend on all fixed parameters.

\begin{thm}\label{th:avg}
For $k\ge2$,
\begin{equation}\label{eq:avg}
 \sum_{q\sh Q}^*\max_{J\subset(x,2x]}|E_J(d_k;q,a)|
                     \ll x L^{(k-3)/2+\eps}.
\end{equation}
The same bound holds when the maximum includes the choice
of any $1\le|a|\le L^B$ coprime to $q$, with the sum then taken
over all $q\sh Q$.
\end{thm}

For a product of intervals we can also put weights on one
additional variable. Let $M\ge1/2$, $Y_i\ge x^\delta$ and
$M\prod_{i=1}^kY_i\asymp x$. Take coefficients
$|\lambda_m|\le L^B\tau(m)^B$, where $\tau=d_2$. Define
\begin{equation}\label{eq:boxdef}
 W(n)=\sum_{\substack{m\sh M,\ y_i\in I_{i,m}\\
                m y_1\cdots y_k=n}} \lambda_m ,
               \qquad I_{i,m}\subset (Y_i,2Y_i].
\end{equation}
The $I_{i,m}$ are intervals. We may impose a fixed number of
further conditions $\prod_i y_i^{b_i}\le C_m$ with positive
thresholds and fixed integer exponents of either sign. Strict
inequalities are allowed. The implied constants may also depend
on the exponents and the constants in $\asymp$.

\begin{thm}\label{th:box}
For every $D>0$,
\begin{equation}\label{eq:box}
 \sum_{q\sh Q}^*\max_{J\subset(x,2x]} |E_J(W;q,a)|
       \ll x L^{-(k+1)/2+\eps}
            \sum_{m\sh M}\frac{|\lambda_m|}m + xL^{-D}.
\end{equation}
Here the representative $a$ is common to the moduli.
\end{thm}

For $k=1$ the two weighted variables in the equation
$my_1-qt=a$ can both be as long as $x^{1-\delta}$ up to
constant factors. We save nearly one logarithm for bounded weights.
For $k\ge2$ and $|\lambda_m|\le1$, summing over all
$q\le x^{1-\delta}$ costs at most one logarithm. This gives
\[
     \sum_{\substack{q\le x^{1-\delta}\\(a,q)=1}}
               \max_{J\subset(x,2x]}|E_J(W;q,a)|
                           \ll x L^{-(k-1)/2+\eps}.
\]
For a final partial dyadic interval of moduli use positivity
of the absolute values, or set the unused phases to zero.

\begin{thm}\label{th:almost}
Let $k\ge2$ and fix $A>0$. Outside a set of $O_A(QL^{-A})$
integers $q\sh Q$, both assertions below hold for every
$1\le|a|\le L^B$ with $(a,q)=1$.
\begin{enumerate}
\item For every interval $J\subset(x,2x]$ with $|J|\ge x L^{-B}$,
\begin{equation}\label{eq:almost}
 \sum_{\substack{n\in J\\n\equiv a\bmod q}} d_k(n)
  =\frac{1+O(L^{-(k+1)/2+\eps})}{\vp(q)}
                  \sum_{\substack{n\in J\\(n,q)=1}}d_k(n).
\end{equation}
\item For every choice of intervals $I_i\subset(Y_i,2Y_i]$,
$Y_i\ge x^\delta$, $\prod_iY_i\asymp x$ with fixed comparison
constants, and every interval $J$, let
$\cB=\{\mathbf y\in\prod_i I_i:\prod_i y_i\in J\}$. Then
\begin{equation}\label{eq:almostbox}
 \#\left\{\mathbf y\in\cB\cap\Z^k:\ \prod_i y_i\equiv a\bmod q\right\}
    =\frac{\operatorname{vol}(\cB)}q
        \left(\frac{\vp(q)}q\right)^{k-1}
         +O\left(\frac{x}q L^{-1+\eps}\right).
\end{equation}
\end{enumerate}
\end{thm}

For example, the same exceptional set allows the modulus to
choose the lengths and the endpoints in \eqref{eq:almostbox}.
It can be made small even compared with the number of primes
in $(Q,2Q]$ for $Q$ tending to infinity. In \eqref{eq:almost},
retaining the exact mean over units is important. Replacing it
by only its leading term can already cost more than the stated
error.

\subsect{Scope of the progression estimates}
For $d_2$, see Grimmelt and Merikoski \cite[Theorem 1.1]{GM}
on almost all moduli near $x^{2/3}$ and their discussion of
the earlier work away from this transition. Their result near
$x^{2/3}$ allows a general representative and trades the
strength of the discrepancy estimate against the size of the
exceptional set. For $d_3$, Fouvry, Kowalski and Michel
\cite[Theorem 1.2]{FKM3} give arbitrary logarithmic savings
in a fixed class on average over prime moduli up to
$x^{9/17-\eps}$. For $d_k$, $k\ge4$, Wei, Xue and Zhang
\cite[Theorem 1]{WXZ} obtain strong savings beyond the
square-root level on a family of squarefree moduli with a
large smooth divisor. Our bounds have fixed logarithmic
exponents and require no condition on the prime factors of $q$.

For primes, Karalis and Cleveland \cite[Theorem 1.1]{KC}
obtain a relative error $O(L^{-1/2+\eps})$ for a fixed representative
with an exceptional set of size $O_A(QL^{-A})$. We follow the
principle of separating the two precisions. Here we can use
prime factors of the integer being counted as well as of the
quotient. The class restriction remains essential in these
arguments. These results leave open the Elliott--Halberstam
conjecture for primes.

\section{Where the lower-order terms enter}\label{sec:idea}

Consider two elementary divisibility tests, $d\mid n$ and
$e\mid n+h$. Their joint density is
\begin{equation}\label{eq:crt}
 \frac{\ind_{(d,e)\mid h}}{[d,e]}
             =\frac1{de}\sum_{r\mid(d,e)} c_r(h),
\end{equation}
where $[d,e]$ is the least common multiple. To use this identity
when summing $d_3(n)d_3(n+h)$, keep the largest factor on each
side free and let $d,e$ be the products of the other factors.
They can both be of order $x^{2/3}$. Counting an interval with
an error of one for each pair loses the asymptotic formula.

A useful way to read \eqref{eq:crt} is to project only one of
the tests. If $d$ is even, for example, the frequencies of
orders one and two in $\ind_{d\mid n}$ add up to
\[
             \frac{1+c_2(n)}{d}=\frac{2\ind_{2\mid n}}d .
\]
Against $\ind_{e\mid n+1}$ with $e$ even, this already gives
the correct zero. More generally the whole expansion is
$d^{-1}\sum_{r\mid d}c_r(n)$. We will retain the small
denominators on one side and test against the other side
without projecting it. The resulting average detects each
common small denominator just once. The weights on $d$ still
remember the position in the interval where the remaining
factor becomes the largest. It is this dependence that will
give the terms below the leading one.

\subsect{When projection is available}
Suppose $n+h=au$, with $a$ the product of one selected prime
in each of several separated ranges. A weight depending on $u$
is allowed to be arbitrary within divisor bounds.
The determinant method for prime predecessors
\cite[\S\S3--5]{OP} and its developments by L\"u, Wang and Wu
\cite{LWW}, Lichtman \cite{Lichtman}, and Hughes \cite{Hughes}
are the source of the comparison. See also Karalis and Cleveland
\cite[Theorem 2.3]{KCM}. In particular we use Hughes's
moment estimate \cite[Theorem 24]{Hughes} and the passage to
an arithmetic graph in his proof of Theorem~28.
We explain the changes to that argument in Section~\ref{sec:graph}.

The conclusion of Hughes's Theorem~28 requires cancellation
in a coefficient involving the M\"obius function. The coefficients
here may all be positive. Instead we stop at his comparison
with major arcs. These arcs contribute a quadratic form in the
small denominators. We compute the mixed term against a
candidate projection and recover the same quadratic form.
Subtracting the projection now gives a small mean square.
Sections~\ref{sec:rough}--\ref{sec:free} carry this out.

\subsect{Why either integer can supply the primes}
Write $A=A^++A^-$ for the two possibilities according as
selection is possible or fails on the first integer, and
$B=B^++B^-$ on the second. Use the identity
\begin{equation}\label{eq:split}
                     AB=AB^+ + A^+B^- + A^-B^- .
\end{equation}
In the first term project $A$. In the second term reverse
the shift and project $B^-$. This is possible because failure
of selection has a sufficiently short expansion in divisibility
tests. Both comparisons give arbitrary logarithmic precision.

Suppose a set of primes of reciprocal mass $\sigma\log L+O(1)$
must be avoided. The cost of this restriction in the mean of
$d_k$ is a factor of order $L^{-k\sigma}$. In the last term
of \eqref{eq:split} both integers avoid such primes. We can
take $\sigma$ arbitrarily close to $1/2$ from below. Thus the
exponent for the error is
\[
                   k+l-2-\frac{k+l}{2}=\frac{k+l}{2}-2 .
\]
We prove this bound both on the integers and in the density
calculation in Section~\ref{sec:absent}. In the progression
problem one of the two integers is $qt$ with the weight on
$q$. It is $t$ that can supply primes without disturbing this
weight. Section~\ref{sec:dyads} explains when it becomes possible
to select primes in $q$ as well.

The last step, in Sections~\ref{sec:exponents}--\ref{sec:residues},
converts the density calculation to a formula in zeta functions.
That conversion alone has a power-saving error. The logarithmic
precision in the final answer comes from the last term of
\eqref{eq:split}.

\section{A comparison with Ramanujan sums}\label{sec:statement}

We specify the selections used in the proof. Fix
\[
 c\ge2,\qquad 0<\vt<1/2,\qquad
              0<\kappa<\min\{\vt,(1-2\vt)/3\}.
\]
As in \cite[\S2]{Hughes} set $w_1=L^\kappa$, $w_{i+1}=8cw_i$,
and take all indices with $cw_i\le L^\vt$. Put
\[
 \cP_i=\{p\text{ prime}:\exp(w_i)<p\le\exp(cw_i)\}.
\]
For a set $T$ of $K$ distinct indices let $\cA_T$ consist of the
products $a=\prod_{i\in T}p_i$, $p_i\in\cP_i$. A weight on
these products will have the form $\xi(a)=\prod_{i\in T}\xi_i(p_i)$,
$|\xi_i(p_i)|\le1$. We call the $p_i$ marks.
Each selection has a fixed number $K$ of marks. We choose $K$
large enough for the desired error.

Let $0<\eta<1/2$ and $B>0$ be fixed. Take a nonzero integer $\nu$
with $|\nu|\le L^B$. For complex functions $\lambda_d$ supported
on a fixed interval $[c_1 x,c_2 x]$, $0<c_1<c_2$, define
\begin{align}
 A(n)&=\sum_{d\mid n}\lambda_d(n),\qquad
                      x^\eta\le d\le x^{1-\eta},\label{eq:Adef}\\
 \cL_R&=\{r\ge1:r/(r,\nu)\le R\},\qquad
 P_R A(n)=\sum_d \frac{\lambda_d(n)}d
                      \sum_{\substack{r\in\cL_R\\r\mid d}}c_r(n).
                                                      \label{eq:Pdef}
\end{align}
The notation $P_RA$ refers to the given representation, including
the coefficients at indices $d$ that do not divide $n$. The factor
$(r,\nu)$ reflects the inverse image of a fraction under
multiplication by $\nu$. For a compactly supported weight $f$
let $\norm{f}_{\rm v}$ denote its supremum norm plus its total
variation, with values at discontinuities included.

\begin{prop}\label{pr:comparison}
Suppose $\norm{\lambda_d}_{\rm v}\le L^B\tau(d)^B$ and
$|\gamma(u)|\le L^B\tau(u)^B$. Given $D,D_0>0$, there are
fixed $A_0\ge D_0$ and $K\ge1$ such that, with $R=L^{A_0}$,
\begin{equation}\label{eq:comparison}
 \sum_{a\in\cA_T}\xi(a)\sum_{u\ge1}\gamma(u)
       (A-P_RA)(au-\nu)\ll x L^{-D}.
\end{equation}
This holds uniformly in $T$, the weights, and $\nu$ in the stated
range. One can impose any fixed lower bound on $K$.
\end{prop}

Here and below all functions of integers are zero on nonpositive
arguments unless otherwise specified. The implied constants and
thresholds for $x$ may depend on the fixed parameters. We will
first prove a mean square for a more restricted convolution.
Fix
\[
 Z=\exp(L^{1-\kappa}),\qquad
 R_Z(n)=\ind_{\lowp(n)> Z},\qquad V_Z=\prod_{p\le Z}(1-1/p),
\]
where $\lowp$ denotes the least prime factor and $\lowp(1)=\infty$.
For $MN\asymp x$ and $M,N\ge x^\rho$ with fixed $0<\rho<1/2$,
let $|u_m|\le L^C$ on $m\sh M$ and set
\begin{align}
 F(v)&=\sum_{\substack{mn=v\\m\sh M,\ n\sh N}}u_mR_Z(n),
 & f_r(y)&=V_Z\sum_{m\sh M}\frac{u_m}{m}
                 \frac{c_r(m)}{\vp(r)}\ind_{y/m\sh N},\label{eq:F}\\
 P(v)&=\sum_{r\in\cL_R} f_r(v)c_r(v).
                                                        \label{eq:PF}
\end{align}
In particular $\norm{f_r}_{\rm v}\ll L^C$.
The ratio in \eqref{eq:F} is the average of an additive character
of frequency $m/r$ over the invertible classes modulo $r$.
This is the appropriate local average for $R_Z$.

Let $\psi$ be the smooth dyadic cutoff supported in $[1,4]$
from \cite[\S4]{Hughes}. With $v_a=\xi(a)\psi(a/Y)$ put
\[
 S(u)=\sum_{a\in\cA_T}v_a F(au-\nu),\qquad
 S_0(u)=\sum_{a\in\cA_T}v_a P(au-\nu).
\]
We need only $Y$ with $\log Y\le K L^\vt$ and
$Y\ge\exp(L^\kappa)/4$.

\begin{lem}\label{le:square}
For any $D_1>0$, with $A_0,K$ chosen sufficiently large in that
order as in Section~\ref{sec:graph},
\begin{equation}\label{eq:L2}
                    \sum_{u\ge1}|S(u)-S_0(u)|^2\ll xY L^{-D_1}.
\end{equation}
\end{lem}

We prove the lemma in Sections~\ref{sec:graph}--\ref{sec:square}.
The averaging over $u$ involves both sums at the same integer.
Treating the two major-arc contributions separately by absolute
values would lose their cancellation.

\section{What the determinant graph supplies}\label{sec:graph}

Let $\psi_1$ be real, smooth, compactly supported, and equal to
one on $[-4,4]$. Set $\psi_\nu(v)=\psi_1(-v/\nu)$. On $\R/\Z$
take the disjoint arcs
\[
 \fM_\nu=\bigcup_{r\in\cL_R}\ \bigcup_{j\bmod r}^{*}
            \left\{\theta:\norm{\theta-j/r}_{\R/\Z}
                                     \le\frac{2R}{|\nu|Y}\right\}.
\]
Indeed $r\le|\nu|R$ and $Y$ exceeds every fixed power of $L$.
A reduced fraction $j/r$ maps under multiplication by $-\nu$
to a fraction of denominator $r/(r,\nu)$. Thus $\fM_\nu$ is the
inverse image of $\fM_1$ and has measure $O(R^3/Y)$.
Define
\[
 t=bmn-am'n',\qquad
 H(t;a,b)=\psi_\nu(t/Y)
           \int_{\fM_\nu}\e\big(\theta(t-\nu(a-b))\big)\dd\theta .
\]

\begin{lem}\label{le:graph}
In the notation of Lemma~\ref{le:square}, take
$E_*>D_1+2C+B+20$, $A_0>E_*+1$ and $K\ge(2E_*+2)/\kappa$.
Then
\begin{align}
 \sum_u|S(u)|^2
  &=\sum_{a,b}v_a\overline{v_b}
    \sum_{m,n,m',n'} u_m\overline{u_{m'}}R_Z(n)R_Z(n') H(t;a,b)
       +O(xY L^{-D_1}). \label{eq:graph}
\end{align}
The two inner pairs have the support of \eqref{eq:F}.
\end{lem}

\begin{proof}
We use the proof in \cite[\S8, pp.~30--36]{Hughes} up to the
comparison following his (8.12). We detail the uniformity needed
here. His $K_0,M,N',\alpha_m,\beta_k$ become $K,M,N,u_m,R_Z(n)$
on our intervals. His band masses $V_i=\sum_{p\in\cP_i}1/p$
are bounded above and below in terms of $c$. The factor
$\prod_{i\in T}V_i^{-2}$ multiplies both sides of the comparison
and is omitted in \eqref{eq:graph}. Write
\[
 f=\exp(L^\kappa),\quad J=\lfloor L^\kappa\rfloor,\quad
          H_0=\lceil L^{\vt+2\kappa}\rceil .
\]
Here $H_0$ is the moment parameter denoted by $R$ in that proof.

\subsect{From the square to pairs of positions}
The number of pairs with $(a,b)>1$ is $\ll Y^2\sum_{p>f}p^{-2}
\ll Y^2/f$. For each $a$ we have
\[
          \sum_{u\ll x/Y}\tau(au-\nu)^2\ll (x/Y)L^3
\]
on the positive arguments. In $\tau^2\le d_4$, deleting a largest
factor leaves a divisor $d\ll x^{3/4}$, necessarily coprime to
$a$ since $(a,\nu)=1$. Sum $4d_3(d)(O(x/(Yd))+1)$ over $d$.
Thus Cauchy's inequality disposes of these pairs on the left.
On the right $|t|\ll|\nu|Y$, so that for a given $mn$ there
are $O(|\nu|)$ possibilities for $m'n'$ and conversely.
Use $2\tau(v)\tau(w)\le\tau(v)^2+\tau(w)^2$ and $|H|\ll R^3/Y$.
Both omissions cost $\ll xY L^{O(1)}/f$.

For $(a,b)=1$ the equation $t=\nu(a-b)$ is equivalent to
$(mn+\nu)/a=(m'n'+\nu)/b\in\Z$. On this equation $\psi_\nu(t/Y)=1$.
Only the comparison can have $t=0$. In that case $mn=ai$,
$m'n'=bi$ and the sum over $i$ of the two divisor bounds is
$\ll 4^K(x/Y)L^3$. Thus the total cost of allowing or removing
these pairs on the comparison side is $O(xL^{O(1)})$.

Replace $\xi_i(p)$ by independent phases $\sigma_p$ of modulus
one and expectation $\xi_i(p)$. For the remaining pairs the
weight is recovered on taking expectations. Fix the phases.
As in \cite[(8.3)--(8.4)]{Hughes} use a common list of $J$
additional distinct primes per band of product $d_0\le D<2d_0$,
coprime to $ab$. The positions are
\[
                 P=(Dbm,n'),\qquad Q=(Dam',n).
\]
Both are primitive when $t\ne0$. Indeed a common prime in $P$
would exceed $Z$, divide $m$ and divide $t$, whereas
$|\nu|Y=o(Z)$. The same holds for $Q$. At a position $P$ with
list product $g$, the endpoint vector is
$\overline{\sigma(g)}u_{P_1/g}R_Z(P_2)$ with the indicated
supports. The phases at the common primes cancel. The supremum
norm is at most $L^C$ and the squared norm with the normalization
of (8.4) is $\ll d_0 Y MN L^{2C}$. Only the size of $u_m$ occurs,
even when $m$ contains primes from the selected bands.

\subsect{Uniformity of the moment comparison}
We check the two changes to \cite[Lemma 32]{Hughes}.
The lengths can be as small as $x^\rho$, and $\nu$ may vary.
Under the change of positions in his Lemma~31 the identity
(8.2) holds exactly and the real parameter is $\nu r_0$ with
$r_0\in[0,1)$. The positions have first coordinates in
$[d_0YM,16d_0YM]$. Thus at each real root the values of the
linear form $z_1-\nu r_0 z_2$, which are ratios of first
coordinates to that of the root, have pairwise ratios between
$1/16$ and $16$, as required in his Section~4. His Theorem~24
is uniform in the parameter and in the finite set of positions.
By (8.2) the determinant of two consecutive model positions
is $O(d_0Y)$. Dividing by the product of the two linear forms
shows that $z_2/(z_1-\nu r_0 z_2)$ changes by $O(d_0Y)$ per
step. Starting at $(1,0)$ gives $z_2=O(H_0d_0Y)$ and
$z_1=O((1+|\nu|)H_0d_0Y)$. Thus the bound on p.~33 can use
$C_{\rm pos}\ll 1+|\nu|$. In (U3) this adds at
most $O(H_0\log L)$ to the logarithm of the absolute path mass.
The latter is still $O(L^{2\vt+3\kappa})=o(L)$, also after
including the normalization. The product $S_*$ of the distinct
primes of a path is $x^{o(1)}$ and prime to $\nu$.

For clarity, the count at the root of such a path in (8.9)
uses \cite[Lemma 35]{Hughes} with lengths $d_0YM,N$.
At each $p\mid S_*$ the line condition selects $p(p-1)$
matrices by Lemma~31(iv), independently of $\nu$.
Hence in a rectangular box the density, apart from the volume,
is $\zeta(2)^{-1}\prod_{p\mid S_*}(p+1)^{-1}$ and the error
divided by $d_0Y MN$ is $O(S_*^4 x^{-\rho/100})$.
Use cubes of side $x^{-\rho/600}$ in place of the cubes on p.~34.
The boundary surfaces there have $x^{o(1)}$ pieces and slopes
$x^{o(1)}$. In fact the position inequalities have transverse
derivative between $1/16$ and $16$ in the relevant coordinate,
and the remaining tests use monotone ratios with derivatives
$-\nu/\tau_j^2$ in the notation of that page, where
$1/16\le\tau_j\le16$. The multipliers, positions and $|\nu|$
are all $x^{o(1)}$. The boundary cubes have total volume
$x^{-\rho/600+o(1)}$ and the sum of the normalized counting
errors over all cubes is $x^{-\rho/200+o(1)}$.
This gives (8.6) with $c_1=\rho/700$. For (8.7) the identical
count applies to one step. The failure estimate (8.5) is
unchanged since $r_0\mapsto-\nu r_0$ preserves Haar measure.
Every fixed lower bound $L^{C^\flat}$ required of $f$ in these
estimates holds for large $x$.

\subsect{Back to the original weights}
In (4.5) of \cite{Hughes} the three terms for the $2H_0$-th
root of the model moment are bounded up to constants by
\[
           L^{\vt-A_0},\quad
           (H_0(J+1)^{-K})^{1/2},\quad
           L^{K+3A_0+1}f^{-1/20}.
\]
By our choices their sum is $o(L^{-E_*})$. Since
$H_0\log L=o(L)$, the power error above is absorbed in (8.10).
In the passage to (8.11), each interval of slopes of length
$1/(d_0YM^2)$ can meet $O(1+|\nu|)$ neighboring intervals
along edges. This multiplies the sum of squared norms of the
neighboring restrictions by at most $O(1+|\nu|)$ relative to
the full squared norm. The bound on the number of states per
interval remains $d_0Y L^{O(KJ)}$, with bounded $2H_0$-th root.
H\"older's inequality as in (8.11) thus gives the upper bound
\[
                \ll (1+|\nu|)d_0 Y MN L^{2C-E_*}
\]
for the pairing on good states. The omitted states cost at most
$d_0Y MN L^{O(1)}(f^{-1/3}+x^{-\rho/700})$ by (8.7).

Finally divide by $d_0$ and sum over its $O(L)$ scales as in
(8.12). The resulting common lists have the law of ordered
independent draws with weights $1/(pV_i)$, restricted to no
repetitions and avoidance of $ab$. The discarded probability is
$O_K((J+1)^2/f)$. Its cost is negligible by the absolute bounds
for the two sides used at the start of the proof, now summed
over all pairs. Taking the expectation over the phases proves
\eqref{eq:graph}.
\end{proof}

\section{A sifted variable in a small modulus}\label{sec:rough}

We start with a single factor on the right of \eqref{eq:graph}.
Its allowed residues modulo $r$ are the units. We need the
replacement by a continuous variable even when a large
Archimedean frequency is present.

\begin{lem}\label{le:rough}
Let $r\le L^{C_0}$, $(b,r)=1$ and $N\ge x^\rho$, $N\ll x$.
For any $E>0$, uniformly for $|v|\le x^2$, we have
\begin{equation}\label{eq:rough}
 \frac1N\left(
  \sum_{\substack{n\sh N\\n\equiv b\bmod r}}R_Z(n)n^{\li v}
       -\frac{V_Z}{\vp(r)}\int_N^{2N}y^{\li v}\dd y
                        \right)\ll_{\rho,C_0,E,\kappa} L^{-E}.
\end{equation}
\end{lem}

\begin{proof}
For later use note the estimate
\begin{equation}\label{eq:rankin}
 \sum_{\substack{s>H\\\topr(s)\le Z}}\frac1s
             \ll L^{O(1)}\exp(-\log H/\log Z) .
\end{equation}
Indeed, with $\theta=1/\log Z$ the Rankin bound uses
$\prod_{p\le Z}(1-p^{\theta-1})^{-1}\ll L^{O(1)}$.
Here $\topr$ denotes the greatest prime factor and $\topr(1)=1$.
Open $R_Z(n)=\sum_{d\mid n,\ \topr(d)\le Z}\mu(d)$.
The contribution from $d>N^{1/2}$ after division by $N$
is bounded by a constant times \eqref{eq:rankin} at $H=N^{1/2}$.
For $d\le N^{1/2}$ the variable $j=n/d$ runs over one class
modulo $r$ if $(d,r)=1$, and the sum is empty otherwise.

For $|v|\le L^{E+5}$ replace each such sum by
$(dr)^{-1}\int_N^{2N}y^{\li v}\dd y$, with error
$O(1+|v|)$ by variation. Restoring the tail in the main term
by \eqref{eq:rankin} gives the density
\[
           \frac1r\prod_{\substack{p\le Z\\p\nmid r}}(1-1/p)
                           =\frac{V_Z}{\vp(r)} .
\]
For $|v|>L^{E+5}$ the integral itself suffices for the bound
on the continuous term. Put $T=N/(dr)\ge x^{\rho/3}$.
For $0\le w<1$ we use
\begin{equation}\label{eq:vdc}
 \sum_{j+w\sh T}(j+w)^{\li v}
        \ll_\rho T\big(|v|^{-1}+x^{-c_\rho}\big),
                  \qquad 1\le |v|\le x^2
\end{equation}
with some $c_\rho>0$. This gives the desired bound after
summing $T/N=1/(dr)$ over $d$.

For completeness, comparison with an integral proves
\eqref{eq:vdc} for $|v|\le T^{1/3}$. Otherwise take $j_0\ge2$
with $T^{j_0-2+1/4}\le |v|\le T^{j_0-1/4}$. The ranges overlap
and $j_0$ is bounded in terms of $\rho$. The derivative of order
$j_0$ of $v\log(y+w)/(2\pi)$ on the summation interval has
absolute value $\asymp_{j_0}|v| T^{-j_0}$. Recall that a phase
on an interval of length at most $T$ with derivative of order
$j_0$ of constant sign and magnitude $\asymp U T^{-j_0}$
gives a power saving over $T$ when
$T^{j_0-2+\omega}\le U\le T^{j_0-\omega}$, $0<\omega<1/2$.
For $j_0=2$ the second derivative estimate is
$O(\sqrt U+T/\sqrt U)$. For the induction use van der Corput's
inequality with shifts $1\le h\le T^{\omega/2}$. The derivative
of order $j_0-1$ of each differenced phase has parameter $hU/T$,
in the required range with $\omega/2$ in place of $\omega$.
This proves \eqref{eq:vdc} uniformly in the translate.
\end{proof}

\section{Averaging the error in the continuous replacement}
\label{sec:frequencies}

There are two sifted variables in \eqref{eq:graph}. Its kernel
restricts two products of size $x$ to within $O(|\nu|)$ of a
fixed ratio in the sense that at most $O(|\nu|)$ values of the
second product occur for each first product. Applying
\eqref{eq:rough} pointwise after separating the variables
would pay for a frequency interval of length at least $x$.
We instead average over the marked integers as well.
This step uses the large-values argument of
\cite[Lemmas 33 and 34]{Hughes}.

\begin{lem}\label{le:continuous}
On the arc $\theta=j/r+\lambda/Y$ in \eqref{eq:graph} make
the replacements
\begin{align}
 \sum_{n\sh N}R_Z(n)\e(jbmn/r)
       &\longrightarrow V_Z\frac{c_r(m)}{\vp(r)}\int_N^{2N}\dd n,
                                                        \label{eq:cont}\\
 \sum_{n'\sh N}R_Z(n')\e(-jam'n'/r)
       &\longrightarrow V_Z\frac{c_r(m')}{\vp(r)}\int_N^{2N}\dd n'.
                                                        \notag
\end{align}
All other factors depending on $n,n'$ remain inside the integrals.
For any $E>0$ the total error after summation and integration
on the right of \eqref{eq:graph} is $O_E(xY L^{-E})$.
\end{lem}

\begin{proof}
Put $X=MN$ and
\[
           w=\frac{bmn}{YX},\qquad w'=\frac{am'n'}{YX}.
\]
Fix residue classes of all six variables $a,b,m,m',n,n'$ modulo
$r$. The classes of $a,b,n,n'$ are units, and the factor of
denominator $r$ in the phase is constant. The number of choices
and the number of arcs cost fixed powers of $L$. It will suffice
to replace each sum on $n$ or $n'$ in a fixed unit class by
the integral with density $V_Z/\vp(r)$.

\subsect{Two Fourier variables}
Multiply \(\psi_\nu(X(w-w'))\e(\lambda X(w-w'))\)
by a smooth cutoff in each variable equal to one on $[1,16]$
and supported in $[1/2,32]$. In the coordinates
$s=X\log(w/w')$, $t'=\log w'$ call the resulting function
$K_\lambda(s,t')$. Its support has $s=O(|\nu|)$ and $t'=O(1)$.
Fourier inversion gives
\[
 \frac1X\iint_{\R^2}\widehat K_\lambda(v/X,z)
                  w^{\li v}(w')^{\li(z-v)}\dd v\dd z,
\]
where the factor $(2\pi)^{-2}$ is in the transform. Take
$H=A_0+2B+4$. For each integer $j_1\ge1$ integration by parts gives
\begin{equation}\label{eq:twok}
 |\widehat K_\lambda(v/X,z)|\ll_{j_1}
 L^B\left(1+\frac{|v|}{XL^H}+\frac{|z|}{L^H}\right)^{-j_1}.
\end{equation}
In fact $X(w-w')=X\exp(t')(\exp(s/X)-1)$ in these coordinates,
and $|\lambda|\le2R/|\nu|$.

Ignoring factors of modulus one from the normalizations of $w,w'$,
the three sums on one side, with the fixed residue classes implicit,
are
\begin{align*}
 B_\lambda(v)&=\frac1Y\sum_b\overline{v_b}\e(\nu\lambda b/Y)b^{\li v},
 & M_0(v)&=\frac1M\sum_{m\sh M}u_m m^{\li v},\\
 N_1(v)&=\frac1N\sum_{n\sh N}R_Z(n)n^{\li v},
 & N_2(v)&=\frac{V_Z}{N\vp(r)}\int_N^{2N}y^{\li v}\dd y .
\end{align*}
The product is $B_\lambda M_0 N_i$ with $i=1$ before the
replacement and $i=2$ after. On the other side the argument
is $z-v$, with conjugated coefficients and the opposite
additive phase. Since $\dd\theta=\dd\lambda/Y$, the total
factor outside the three integrals in $\lambda,v,z$ is
$(YX)^2/(XY)=XY$.

\subsect{The mean square that suffices}
Uniformly on any interval $I$ of length $T\ge1$ we have
\begin{equation}\label{eq:means}
   \int_I|M_0(v)N_i(v)|^2\dd v\ll L^{O_C(1)}(1+T/X)
                         \quad(i=1,2).
\end{equation}
For $i=1$ use the mean value theorem for Dirichlet polynomials.
The coefficient of $d^{\li v}$ is bounded by $L^C\tau(d)/X$
with $X<d\le4X$. For $i=2$ use $|M_0|\ll L^C$ and
$|N_2(v)|\ll(1+|v|)^{-1}$. As $|B_\lambda|\ll1$,
\eqref{eq:twok}, \eqref{eq:means} and Cauchy's inequality
in $v$ allow restriction to $|v|\le XL^{H+1}$ and
$|z|\le L^{H+1}$ with any fixed logarithmic precision.
Indeed on a dyadic range of length $T$ in $v$ the two sides
together cost at most $L^{O_C(1)}(1+T/X)$ before the transform.
The remaining $z$-length and the $\lambda$-length cost fixed
powers of $L$ on the central ranges. By telescoping the two
replacements and applying Cauchy's inequality again, it remains
to prove, for every fixed $E_1>0$, that
\begin{equation}\label{eq:enough}
 \int_{|v|\le 2XL^{H+1}}
       |B_\lambda(v)M_0(v)(N_1(v)-N_2(v))|^2\dd v
                                              \ll_{E_1} L^{-E_1}.
\end{equation}

\subsect{The large values of a prime sum}
Open the class of $b$ by multiplicative characters. Write
$Y^{-1}=b^{-1}(b/Y)$ in $B_\lambda$. The Mellin transform on
the imaginary axis of $y\psi(y)\e(\nu\lambda y)$ has integral
norm $\ll L^{O(A_0+1)}$ by two integrations by parts.
After inversion the sum over $b$ factors into harmonic prime
sums with a common shift of $v$. Bound all but one of the
prime sums by their masses $V_i$. Splitting the remaining band
into $O(L)$ dyadic intervals, we may by Minkowski's inequality
replace $B_\lambda$ in \eqref{eq:enough}, at a fixed logarithmic
cost, by
\[
      B_1(v)=P_1^{-1}\sum_{p\in\cP_i\cap[P_1,2P_1)}c_p p^{\li v},
  \qquad |c_p|\le1,\quad 2P_1\ge f,\quad \log P_1\le L^\vt.
\]
The common frequency shift is absorbed in $c_p$.

Fix $E_2$ as large as needed. Where $|B_1|\le L^{-E_2}$ use
\eqref{eq:means}. The number of unit intervals with integer
endpoints meeting the complementary set within the range of
\eqref{eq:enough} is $x^{o(1)}$. To see this, put
$T_0=8XL^{H+1}$ and $j_2=\lfloor\log T_0/\log(2P_1)\rfloor$.
The sum of squared coefficients of $B_1^{j_2}$ is at most
$j_2!(2/P_1)^{j_2}$ by unique factorization. The supremum of
$|g|^2$ on a unit interval is bounded by the integral of
$|g|^2+2|gg'|$ there. Using the mean value theorem on
$g=B_1^{j_2}$ and $g'$ bounds the number of such intervals by
\[
 \ll L^{2E_2 j_2+2} T_0 j_2! (2/P_1)^{j_2}
 \le \exp\big(O_{E_2,H}(L^{1-\kappa}\log L+L^\vt)\big).
\]

Call this family of intervals $\cI$. We have
\begin{equation}\label{eq:dual}
                 \sum_{I\in\cI}\sup_I|M_0|^2\ll L^{2C+1}.
\end{equation}
Choose a maximizing point $v_I$ on each closed interval
and separate the intervals by their left endpoints modulo
three. In each class apply duality to the matrix
$(m^{\li v_I})_{I,m\sh M}$, with the residue restriction
in the input vector. By \eqref{eq:vdc} with $w=0$, or
\cite[Lemma 33]{Hughes}, the absolute row sums of the Gram
matrix are
\[
    \ll M + M\sum_{1\le j\le 2T_0}1/j
                      + M x^{-c_\rho}\#\cI \ll ML.
\]
The squared input norm is $\ll L^{2C}/M$. This proves
\eqref{eq:dual}. On $\cI$, \eqref{eq:rough} gives any fixed
logarithmic saving for $N_1-N_2$. Together with
\eqref{eq:dual} it proves \eqref{eq:enough}.
Finally summing the phases over the unit classes of $n,n'$
gives $c_r(m),c_r(m')$ since $jb,ja$ are units. This proves
\eqref{eq:cont}.
\end{proof}

\section{Three occurrences of the same quadratic form}\label{sec:square}

\begin{proof}[Proof of Lemma~\ref{le:square}]
Define
\begin{equation}\label{eq:common}
 \cH=\sum_{a,b}v_a\overline{v_b}\sum_{r\in\cL_R}c_r(\nu(b-a))
          \int_{\R}f_r(au-\nu)\overline{f_r(bu-\nu)}\dd u .
\end{equation}
We will identify each of $\sum|S|^2$, $\sum|S_0|^2$ and
$\sum S\overline{S_0}$ with $\cH$ to within $O(xY L^{-D_1})$.

\subsect{The major arcs}
In \eqref{eq:cont} change variables to $y=mn$, $y'=m'n'$.
Their weights sum to $f_r(y)$ and $\overline{f_r(y')}$.
Summing the remaining phases over $j$ gives $c_r(\nu(b-a))$.
For each $a,b,r$ we are left with the integral
\begin{align*}
 \iint_{\R^2} f_r(y)\overline{f_r(y')}\psi_\nu((by-ay')/Y)
 \left\{\frac1Y\int_{|\lambda|\le2R/|\nu|}
    \e\left(\lambda\frac{by-ay'+\nu(b-a)}Y\right)\dd\lambda\right\}
    \dd y\dd y'.
\end{align*}
Set $y=au-\nu$, $y'=bu-\nu-Yz/a$, with absolute Jacobian $Y$.
The support gives $z=O(|\nu|)$. We may drop $-Yz/a$ in
$f_r(y')$ at an integrated cost $O(L^{O(1)}/Y)$ per $a,b,r$.
Indeed the $L^1$ distance to a translate is bounded by the
translation length times the total variation, and the change
from $bu$ to $u$ saves $1/b$. What remains in $z,\lambda$ is
\[
 \int_{\R}\psi_\nu(z+\nu(a-b)/Y)
    \int_{|\lambda|\le2R/|\nu|}\e(\lambda z)\dd\lambda\dd z
                                        =1+O_j(R^{-j})
\]
for every $j$. Scale $z$ by $|\nu|$ and use Fourier inversion
and the plateau of $\psi_1$. The full Fourier integral gives
$\psi_1((b-a)/Y)=1$ since $a,b\in[Y,4Y]$, and the discarded
frequencies have size larger than $2R$ in the scaled variable. The sum of the variation errors
is $O(YL^{O(1)})$ and the inversion error is
$O_j(xY L^{O(1)} R^{-j})$, with the exponent of $L$
independent of $j$. Lemmas~\ref{le:graph} and
\ref{le:continuous} now give the assertion for $\sum|S|^2$.

\subsect{The square of the projection}
For $r,s\in\cL_R$ we have $(ab,rs)=1$. The periodic mean in $u$
is
\begin{equation}\label{eq:periodic}
 \E_{u\bmod [r,s]}c_r(au-\nu)c_s(bu-\nu)
                  =\ind_{r=s}c_r(\nu(b-a)).
\end{equation}
Indeed, on expanding the two Ramanujan sums, the frequencies
in $u$ must be opposite reduced fractions, so $r=s$.
If the first numerator before multiplication by $a$ is $j$,
the second must be $-ja/b$ modulo $r$, giving the stated sum.
Summation against the two weights $f_r,\overline{f_s}$ therefore
gives \eqref{eq:common} with error $O(Y^2 L^{O(1)})$ by bounded
variation, using the period bound $[r,s]\le rs$.
Here and below $Y=x^{o(1)}$.

\subsect{The mixed term}
In $\sum S\overline{S_0}$ write $u=(mn+\nu)/a$. For each
$a,b,m,r$, integrality requires $(a,m)=1$ and fixes the unit
class $-\nu/m\bmod a$ of $n$. As $(a,r)=1$ we can prescribe
a unit class modulo $r$ as well. In each resulting class
modulo $ar$ the density of $R_Z$ is $V_Z/(\vp(a)\vp(r))$,
with counting error $O_E((N/a)L^{-E})$ on any subinterval
of $(N,2N]$, for every $E$.

To check the last assertion, all primes of $ar$ are at most
$Z$. Use upper and lower Bonferroni sums for the primes up to
$Z$ outside $ar$ to successive depths $j,j+1$ with
$j=\lceil C_E\log L\rceil$. The gap in the relative densities
is bounded by a tail of $\sum_i(\sum_{p\le Z}1/p)^i/i!$,
which is $O_E(L^{-E-2})$ for $C_E$ sufficiently large.
The integer errors cost at most $O(Z^{j+1})=x^{o(1)}$.
This proves the assertion. By partial summation it applies
against $\overline{f_r(bu-\nu)}$ at a fixed logarithmic cost.
Summing the errors over $m,a,b,r$ and the unit classes costs
$O_E(xY L^{O(1)-E})$, with exponent independent of $E$.

The unit average of the remaining Ramanujan sum equals
\begin{equation}\label{eq:mixed}
 \frac1{\vp(r)}\sum_{n\bmod r}^{*}
           c_r\big((bmn+\nu(b-a))/a\big)
           =\frac{c_r(m)}{\vp(r)}c_r(\nu(b-a)).
\end{equation}
Division inside $c_r$ uses the modular inverse. Expand the sum
and average each additive character over $n$ first. The identity
holds also for $(m,r)>1$. On changing variables from $n$ to $u$,
the density and Jacobian give $V_Z a/(m\vp(a))$ times
\eqref{eq:mixed}. We have $a/\vp(a)=1+O_K(1/f)$ with
$f=\exp(L^\kappa)$. The harmonic mass of $m\sh M$ not coprime
to $a$ is $O_K(1/f)$. We can therefore replace the ratio by
one and restore all $m$ in the integral at a cost
$O(xY L^{O(1)}/f)$. The sum over $m$ gives exactly
$f_r(au-\nu)$ times $c_r(\nu(b-a))$. Thus the third expression
also equals \eqref{eq:common} up to the claimed error.
Subtracting the two mixed terms from the two squares gives
\eqref{eq:L2}.
\end{proof}

\section{Reassembling the free factor}\label{sec:free}

\begin{proof}[Proof of Proposition~\ref{pr:comparison}]
First consider $F-P$ in place of $A-P_R A$. For
$|u_m|,|\gamma|\le L^C$, Cauchy's inequality in $u$ and
Lemma~\ref{le:square} give the bound $O(xL^{C-D_1/2})$
per $Y$, since $u\asymp x/Y$ on the support. We sum over
$O_K(L)$ values of $Y$. We will also use this estimate for
coefficients of divisor growth.

\subsect{Order of the truncations}
If $|u_m|\le L^C\tau(m)^C$, then, for $w\asymp x$,
\begin{equation}\label{eq:divbound}
               |F(w)|+|P(w)|\ll L^{C'}\tau(w)^{C'}
\end{equation}
with $C'$ independent of $A_0,K$. Indeed, using
$|c_r(m)|\le(m,r)\le\sum_{d\mid(m,r)}d$ and
$\tau(dj)\le\tau(d)\tau(j)$, one has
\[
  \sum_{m\sh M}\frac{\tau(m)^C |c_r(m)|}m
                    \ll L^{O_C(1)}\tau(r)^{C+1}.
\]
By the same argument, for fixed $H>0$,
\[
   \sum_{r\le|\nu|R}\frac{\tau(r)^H |c_r(w)|}{\vp(r)}
                      \ll L^{O_H(1)}\tau(w)^{H+1}.
\]
Here $r/\vp(r)\ll L$ and $|\nu|R\le x$ for sufficiently large
$x$. These bounds prove \eqref{eq:divbound}. We use throughout
the elementary divisor estimates
$\sum_{n\le x}\tau(n)^b\ll_b xL^{O_b(1)}$ for fixed $b\ge0$,
which follow by comparison with a suitable $d_j$.

The part $|u_m|>L^T$ satisfies
$|u_m|\ind_{|u_m|>L^T}\le L^{2C-T}\tau(m)^{2C}$.
Apply the same argument to this majorant, and analogously
to the tail of $\gamma$. Each $w+\nu$ has at most
$\tau(w+\nu)$ representations as $au$, with
$\tau(u)\le\tau(w+\nu)$. By Cauchy's inequality and the
divisor estimates the cost is $O(xL^{O_{B,C}(1)-T})$.
Thus $T$ can be chosen before $D_1,A_0,K$, in that order.
The proof gives any prescribed logarithmic saving for
$F-P$ with divisor bounds. This also holds with the cutoff
$\psi(a/Y)$ kept and $\gamma$ restricted to $u\asymp x/Y$.

\subsect{Dividing the cofactor}
Write $w=d s n$ where $s$ contains all prime powers of $w/d$
at primes $\le Z$, so $R_Z(n)=1$. Put $m=ds$. We can restrict
to $s\le x^{\eta/3}$. By \eqref{eq:rankin} the number of
$w\asymp x$ with a divisor $s$ violating this is
$\ll xL^{O(1)}\exp(-(\eta/3)L^\kappa)$, enough by the moment
bounds just used. Split $m,n$ into ordinary dyadic intervals.
All pairs of intervals meeting the requirements have
$MN\asymp x$, $M,N\ge x^{\eta/2}$ for large $x$.

It remains to put $\lambda_d(w)$ into $u_m$. On the integers,
each weight is a linear combination of interval indicators
with sum of absolute coefficients at most
$2\norm{\lambda_d}_{\rm v}$, by taking successive differences.
One can equivalently average single intervals, independently
for each $d$, with scalar weights of this size. Indeed divide
the absolute coefficients by their sum to get the probabilities
and absorb the phases into the scalar weights. By linearity and
uniformity we need only one interval per $d$.

For $w=au-\nu$, encode each endpoint by comparing $au$ to a
half-integer $y_d\asymp x$. The truncated Perron formula
for $\ind_{au>y_d}$ on the line $\Re z=1/L$ at height $x^4$
integrates $(au/y_d)^z/(2\pi\li z)$ with error $O(x^{-3})$
since $au\asymp x$ and $|au-y_d|\ge1/2$. We restrict $u$
accordingly from the start on each dyadic piece. The integral
norm costs $O(L)$. The phases of $a^z$ factor over the marks,
and their real powers can be normalized by the upper endpoints
of the bands at total cost $\exp(O(KL^{\vt-1}))$. Put $u^z$
into $\gamma$ and $y_d^{-z}$ into the coefficient at $d$.
Summing the latter over $ds=m$ gives a divisor bound with
fixed exponents. Thus the estimate for $F-P$ applies under
the integral. Inverting the same Perron integral on the
projected side restores the interval at $w$. The errors of
Perron are negligible on both sides by the absolute estimates
in \eqref{eq:divbound}. There are only fixed powers of $L$
from the partitions and integrals, allowed for in the initial
choice of precision.

\subsect{Summing the projections}
For given $w,d,s$ on the support exactly one dyadic interval of
$n$ contains the \emph{real number} $w/(ds)$. Thus the projected
sum uses all $s\le x^{\eta/3}$ with $\topr(s)\le Z$.
Extend to all such smooth $s$ by \eqref{eq:rankin}. Even the
trivial cost of summing over $r\le|\nu|R$ is a fixed power of
$L$. For $r\in\cL_R$ we now have
\begin{equation}\label{eq:recombine}
        V_Z\sum_{\topr(s)\le Z}\frac{c_r(ds)}{s\vp(r)}
                                      =\ind_{r\mid d}.
\end{equation}
In fact $V_Z/s$ is a probability on these integers. The valuations
at the primes of $r$ are independent with tails
$\Prob(v_p(s)\ge j)=p^{-j}$. Truncated at $v_p(r)$, they have
the law for a uniformly chosen residue modulo $r$.
Since $c_r(ds)$ depends only on these truncated valuations, we
can average it over all residues instead. Each reduced additive
character then has mean $\ind_{r\mid d}$. This proves
\eqref{eq:recombine}, and \eqref{eq:Pdef} follows on summing
over $d$. This is where the free factor is used.
\end{proof}

\section{Joint densities and the two free variables}\label{sec:averages}

We now apply Proposition~\ref{pr:comparison}. Throughout
Sections~\ref{sec:averages}--\ref{sec:exception} the integers
$w$ and $v=w+h$ lie in fixed ranges comparable to $x$,
with $1\le |h|\le L^B$. In the progression problem $h=-a$.
Let $A(w)$, $B_1(v)$ be divisor sums with respective coefficients
$\lambda_d(w),\mu_e(v)$, including cutoffs. Define
\begin{align}
 \cS_h(A,B_1)&=\sum_w A(w)B_1(w+h),\notag\\
 \cM_h(A,B_1)&=\int_{\R}\sum_{d,e}\lambda_d(y)\mu_e(y+h)
                    \frac{\ind_{(d,e)\mid h}}{[d,e]}\dd y .
                                                        \label{eq:density}
\end{align}
We also use $\cM_h$ for further divisibility restrictions. Its
meaning is to take the expectation of the two divisibility tests
at $U,U+h$ for a uniform residue $U$ modulo a common multiple of
all required moduli, and then integrate over the independent
size variable $y$. For example, on $d\mid U$ the condition
$p\mid U/d$ means $dp\mid U$. All the tests are finite.
The interval of integration is always restricted by the cutoffs.

\subsect{Three choices of divisor sum}
The following representations specify which variable runs freely.
They also specify the integer on which we select the marks.

\begin{enumerate}
\item For $k\ge2$ let $\ba=(\alpha_1,\ldots,\alpha_k)$ with
$|\Re\alpha_i|\le B/L$, $|\Im\alpha_i|\le L^B$, and put
\[
 d_{\ba}(w)=\sum_{n_1\cdots n_k=w}\prod_i n_i^{-\alpha_i}.
\]
This includes $d_k$ at $\ba=0$. Choose as free factor the
\emph{first} among the largest $n_i$. If its position is $j$,
the other factors have product $d$ and the conditions at $y$ are
\[
           y/d> n_i\quad(i<j),\qquad y/d\ge n_i\quad(i>j).
\]
The weight is $(y/d)^{-\alpha_j}\prod_{i\ne j}n_i^{-\alpha_i}$
on these conditions and the interval of interest. Sum over
lists and positions to obtain $\lambda_d(y)$. It vanishes
unless $d\ll x^{1-1/k}$, and
\begin{equation}\label{eq:maxcoef}
 |\lambda_d|\ll_{k,B}d_{k-1}(d),\qquad
 \norm{\lambda_d}_{\rm v}\ll_{k,B}(1+L^B)d_{k-1}(d).
\end{equation}
We select on $w$ itself.

\item For $W$ in \eqref{eq:boxdef}, the free factor is $y_1$.
Fix $m,y_2,\ldots,y_k$ and put $d=m y_2\cdots y_k$.
Apply the size tests at $y_1=y/d$. Each monomial comparison
cuts out an interval in this variable. Sum the weights of these
lists to obtain $\lambda_d(y)$, distinguishing this sum from
the coefficient $\lambda_m$ in \eqref{eq:boxdef}.
We have $d\ll x^{1-\delta}$. We select on $w/m$.

\item For progressions take the sum
\begin{equation}\label{eq:progweight}
       B_1(v)=\sum_{\substack{q\mid v\\q\sh Q}}
                           b_q\ind_{v+a\in J_q},\qquad |b_q|\le1.
\end{equation}
The free factor is $t=v/q$, on which we select.
We will first take $b_q=0$ for $(q,a)>1$.
\end{enumerate}
In particular the second choice includes the case of one
fixed factor $m=1$. In each representation we have divisor
indices $\le x^{1-3\eta}$ and variation norms
$\ll L^{C_1}\tau(d)^{C_1}$ for some fixed $\eta>0,C_1>0$.
Here and later we may decrease $\eta$.

\subsect{The mean over reduced classes}
When $(q,a)=1$ the density in \eqref{eq:density} for $d,q$ is
$\ind_{(d,q)=1}/(dq)$. Write
\[
 R_q(A,J)=\int_J \sum_{(d,q)=1}\frac{\lambda_d(y)}{dq}\dd y .
\]
For either of the first two choices, uniformly in $J$,
\begin{equation}\label{eq:reference}
 \frac1{\vp(q)}\sum_{\substack{w\in J\\(w,q)=1}}A(w)
                   =R_q(A,J)+O(x^{1-3\eta+o(1)}/q).
\end{equation}
On writing $w=dj$, use M\"obius inversion to count $j$ coprime
to $q$, with error at most $\tau(q)$ per interval, then use
the variation bound. The sum of the errors over $q\sh Q$
has a power saving. Also, if $Q\le x^\eta$, counting $dj$
in the required class directly costs $O(x^{1-3\eta+o(1)})$
per $q$, which suffices even for the pointwise results below.
Thus we may assume $Q>x^\eta$. For the later interchange of $q$
and $t$ we choose $\eta$ with slack in the length bounds, or
decrease the parameter in Proposition~\ref{pr:comparison}.
In particular, when $Q>x^\eta$ we have $t\ll x^{1-\eta}$
and can use $\eta/4$ in place of $\eta$ in the selection
argument for the interchanged variables. The initial $K$ can
be chosen for this smaller parameter throughout.

\subsect{The cost of failing to find primes}
Choose $\vt,\kappa,c$ as in Section~\ref{sec:statement}.
If $\cP$ is the union of the bands after any bounded number
of omissions, put
\[
   P_{\cP}(j)=\ind_{p\nmid j\ \text{for all }p\in\cP},\qquad
   V=\prod_{p\in\cP}(1-1/p),\qquad
   \sigma=(\vt-\kappa)\frac{\log c}{\log(8c)}.
\]
Mertens' estimate, summed along the geometric progression of
the $w_i$, gives
\begin{equation}\label{eq:V}
        \sum_{p\in\cP}1/p=\sigma\log L+O(1),
                      \qquad V\asymp L^{-\sigma}.
\end{equation}
We can make $\sigma$ as close as desired to $1/2$ by first
choosing $\vt$ close to $1/2$, then $\kappa$ small and $c$
large. These choices precede $K$. Write $A^+$ and $A^-$
for the contributions in which the integer specified for
selection has prime factors in at least $K$ distinct bands,
or fewer than $K$, respectively. A band with such a prime
factor is called occupied. For the last two representations
the split is made for each summand. In the density the split
uses $U$ or the corresponding quotient of $U$, and likewise
for $B_1$ on $U+h$.

\section{The terms with a successful selection}\label{sec:selection}

\begin{prop}\label{pr:split}
For each $H>0$ the parameters $A_0,K$ can be chosen so that
\begin{align}
  (\cS_h-\cM_h)(A,B_1)
       &=(\cS_h-\cM_h)(A^-,B_1^-)+O_H(xL^{-H}) .
                                                    \label{eq:spliterr}
\end{align}
Here the two sides can be any of the representations of
Section~\ref{sec:averages}. The comparison holds separately
for $AB_1^+$ and $A^+B_1^-$. In either of those comparisons
one can impose on the side being projected the avoidance of
any union of bands on its specified integer. One can also
make the selection from all but a fixed number of the bands.
\end{prop}

\begin{proof}
We give two representations of a successful selection. One
places the marks in Proposition~\ref{pr:comparison}. The other
computes the density after that proposition has been used.

\subsect{Extracting the marks}
For the integer $j$ being tested write
$\omega_i(j)=\#\{p\in\cP_i:p\mid j\}$. For a $K$-set $T$ of
indices let $T^-$ consist of the available indices below
$\max T$ outside $T$. Set
\[
  \rho_T(j)=\prod_{i\in T}\frac1{1+\omega_i(j)}
                      \prod_{i\in T^-}\ind_{\omega_i(j)=0}.
\]
Away from squares of band primes, the indicator that $T$
consists of the first $K$ occupied indices equals
\begin{equation}\label{eq:mark}
                  \sum_{\substack{b\in\cA_T\\b\mid j}}\rho_T(j/b).
\end{equation}
This is the selection of \cite[Lemma 14]{Hughes}. In each
occupied band every choice has weight $1/\omega_i(j)$.
Even in the presence of squares the sum is at most one.
On the integers $w,v\asymp x$ the cost of discarding squares
of band primes is $O_H(xL^{-H})$ for all $H$ by the bound
$x\sum_{p>f}1/p^2\ll x/f$ and the divisor moments.
The same is true of restoring these integers in any of the
expressions below with fixed divisor bounds. There are
$O((\log L)^K)=L^{o(1)}$ choices of $T$.

Call the argument of the side supplying the marks $z$.
We need weights of the form $\xi(b)\gamma(u)$ with $z=bu$.

\begin{itemize}
\item For $d_{\ba}$, multiplicativity away from squares gives
\[
       d_{\ba}(bu)=d_{\ba}(u)
             \prod_{p\mid b}\Big(\sum_i p^{-\alpha_i}\Big).
\]
Normalize each factor by a constant depending on $k,B$
and use $\rho_T(u)$ in the weight on $u$.
\item In \eqref{eq:progweight}, $j=z/q$ and $q\mid u$.
Sum the coefficients over $q\mid u$ with $\rho_T(u/q)$.
The tests $bu+a\in J_q$ will be separated below.
\item For \eqref{eq:boxdef}, assign each selected prime to
the variable $y_i$ containing it. This is unique off the
discarded squares. Sum over the $k^K$ assignments, and for
each let $b_i$ be the product assigned to $y_i$.
Write $y_i=b_i y_i'$ and $u=m\prod_i y_i'$. The weight
$\lambda_m\rho_T(\prod_i y_i')$ is independent of the selected
primes, once the size conditions are separated.
\end{itemize}

Here is the separation for the last two cases and any remaining
interval cut. The integer variables can first be bounded by a
fixed power of $x$ since the opposite weight restricts $z$
to a fixed range comparable to $x$. A tested monomial before
extraction has rational values with numerator and denominator
$\le x^{C_2}$ for a fixed $C_2$. Move each threshold between
consecutive possible values, preserving the strict or weak
inequality, at distance $\gg x^{-2C_2}$ from both. Constant
tests can be omitted. This is done for each fixed $m$ or $q$
using the whole range of the original variables. A product
interval is handled in the same way after translating its
endpoints where needed. Truncated Perron on $\Re s=1/L$ at
height $x^{C_3}$, $C_3$ sufficiently large in terms of $C_2$,
gives error $O(x^{-10})$ and integral norm $O(L)$ per cut.
The factors on the $b_i$ multiply over the primes of $b$.
The real powers are bounded after normalization as in
Section~\ref{sec:free}. The threshold depending on $m$ or $q$
remains with $u$. Summing over the remaining factorizations
of $u$ gives divisor growth with exponents independent of $K$.
Thus the total logarithmic cost of separation has a fixed
exponent independent of $A_0,K$.

\subsect{Expressing failure by divisor sums}
For this second representation, prescribe the set of occupied
bands of size less than $K$ and use inclusion-exclusion on
that set. The result is a sum of $L^{o(1)}$ avoidance tests.
Success can be expressed by subtracting failure from the full
sum. For each avoidance test, expand by M\"obius inversion up
to products $s$ of fewer than $j_0=\lceil C_4\log L\rceil$
distinct primes in the indicated bands. We have
$s\le\exp(O_{C_4}(L^\vt\log L))=x^{o(1)}$.
The new divisor required in the three representations is,
respectively,
\begin{equation}\label{eq:newd}
         [d,s],\qquad m[y_2\cdots y_k,s],\qquad qs .
\end{equation}
In the middle expression $m$ is outside the least common
multiple even when $(s,m)>1$. After grouping by the new
divisor $j$, the coefficient has variation norm
$\ll L^{C_5}\tau(j)^{C_5}$. Indeed all the old factors apart
from the free one divide $j$, as does $s$. We may take $C_5$
independent of $K,A_0,C_4$. The new divisors are at most
$x^{1-2\eta}$ for large $x$.

The error of truncation is bounded by the number of subsets
of $j_0$ such primes dividing the whole integer. It is zero
unless there are at least $j_0$ of them. The proportion of
integers in this last event is at most a constant times
\[
         \frac1{j_0!}\left(\sum_i\sum_{p\in\cP_i}1/p\right)^{j_0},
\]
using the count of multiples up to a constant times $x$.
This also bounds the probability for a uniform residue.
It saves any prescribed power of $L$ for large enough $C_4$.
The subset count itself is bounded by the divisor count.
In the density all necessary fixed moments of the absolute
divisor sums, even multiplied by fixed powers of
$2^{\sum_i\omega_i}$, are bounded by powers of $L$.
Indeed, for each marginal separately extend the local sums of
divisors at primes $\le O(x)$ to all exponents with probabilities
$\Prob(p^j\mid U)=p^{-j}$. Each local moment is $1+O(1/p)$.
This majorizes the original finite tests and gives the bound
by Mertens' estimate. H\"older's inequality combines the two
marginals without independence. The same moment bounds on the
integers follow from divisor estimates. Thus the truncation
costs $O_H(xL^{-H})$ in both calculations.

\subsect{Recovering the joint density}
Take first $AB_1^+$ and then $A^+B_1^-$. Call the side to
be projected $C$ and the marked side $D'$, and call their
arguments $w',w'+\nu$ with $\nu=h$ or $-h$. Use the divisor
representation for $C$. Its terms with indices $j<x^\eta$
can be compared directly with their density by expanding $D'$
also in divisors. For each pair, the error from a progression
and a weight of bounded variation is at most a constant times
the product of the two variation norms, whether or not the
congruences are compatible. The sum of these errors is
$O(x^{1-\eta+o(1)})$.

For $j\ge x^\eta$ use the first representation of the marked
side, followed by Proposition~\ref{pr:comparison} and inversion
of the separated tests. The cost of replacing $C$ by $P_R C$
in this part is $O_H(xL^{-H})$. For fixed $w'$ the projection
is bounded by $L^{O(1)}\tau(w')^{O(1)}$ with exponents
independent of $A_0,K$. Indeed sum first over multiples $j$
of $r$ in \eqref{eq:Pdef} and use the argument of
\eqref{eq:divbound}. Thus the restorations and divisor
expansions just described are valid against the projection too.

Use now the divisor representation of $D'$, with divisor $e$.
The periodic mean of $c_r(w')\ind_{e\mid w'+\nu}$ is
$c_r(\nu)\ind_{r\mid e}/e$ by the additive characters.
The error on an interval is $O(r^2)$ by grouping the
progression in periods of $r$, and the same bound times the
variation norms applies to the weights. The factor $1/j$
in the projection makes the sum over $j$ cost a power of
$L$. Hence the total summation error is
$O(x^{1-2\eta}L^{O(1)})$. To recover \eqref{eq:crt}, restore
the missing $r\mid(j,e)$ with $r\notin\cL_R$. Their total
contribution is at most
\[
        x L^{O(1)}\sum_{r>R}\frac{|c_r(\nu)|\tau(r)^{O(1)}}{r^2}
                      \ll xL^{O(1)+B} R^{-1/2},
\]
by summing over multiples on both sides. The exponents in
this bound are independent of $A_0,K$. We may therefore
choose the required precision and the lower bound on $A_0$
before applying Proposition~\ref{pr:comparison}.
This gives \eqref{eq:density} for each of the two products.
Identity \eqref{eq:split} finishes the proof.
\end{proof}

\section{When both selections fail}\label{sec:absent}

If both selections fail we can delete at most $2K$ bands and
require avoidance of their complement $\cP$ on both specified
integers. This gives an upper bound after taking absolute values
and summing over $L^{o(1)}$ choices of omitted bands. We record
the estimates used to treat these positive sums. We write
$f=\exp(L^\kappa)$ for the lower cutoff of all the bands.

For $j\ge2$ write
\[
 \Delta_j(n)=\sup_{\mathbf u\in\R^{j-1}}
 \#\left\{(d_1,\ldots,d_{j-1}):\prod_i d_i\mid n,\
                   u_i<\log d_i\le u_i+1\right\},
                   \qquad \Delta_1(n)=1.
\]
We use either $F=d_j$ with $\ell(F)=j$ or $F=\Delta_j$ with
$\ell(F)=1$. For both choices,
\begin{equation}\label{eq:delta}
                 F(n)\le F(bn)\le d_j(b)F(n).
\end{equation}
For the upper bound distribute $b$ among the $j$ factors,
which is possible prime by prime. Each distribution merely
translates the intervals for the remaining factors.

\begin{lem}\label{le:avoid}
Let $x^{\eta_1}\le T\ll x$ for fixed $\eta_1>0$. With
$P=P_{\cP}$ as in \eqref{eq:V}, we have
\begin{align}
  \sum_{n\sh T}\frac{P(n)}n&\ll V, \label{eq:freeV}\\
  \sum_{n\le T}\frac{P(n)F(n)}n
                        &\ll (VL)^{\ell(F)} L^{o(1)} . \label{eq:harmV}
\end{align}
Suppose $1\le C\ll x$, $1\le |A_1|\le L^B$, $(A_1,C)=1$.
For $T^{1/2}\le T'\le T$ and any two of the above choices,
\begin{align}
 \sum_{T<n\le T+T'}(PF_1)(n)(PF_2)(|Cn-A_1|)
            &\ll T' (VL)^{\ell(F_1)+\ell(F_2)}L^{-2+o(1)} .
                                                        \label{eq:hen}
\end{align}
\end{lem}

\begin{proof}
For \eqref{eq:freeV} use the upper Bonferroni sum to even
depth of order $C_6\log L$ with $C_6$ sufficiently large.
The error on the density is $O(L^{-10})$ as in
Section~\ref{sec:selection}, and the rounding errors cost
$x^{o(1)}$ before division by $T$. For $d_j$ in \eqref{eq:harmV}
the Euler product up to $T$ omitting $\cP$ gives $O_j((LV)^j)$.

For $\Delta_j$ we use the average order bound of Hall and
Tenenbaum \cite[p.~163]{HT},
\[
         \sum_{n\le z}\Delta_j(n)\ll_j
            z\exp\big(O_j(\sqrt{\log\log z\log\log\log z})\big)
\]
for large $z$. Multiply the left of \eqref{eq:harmV} by the
sum of $1/u$ over $u\le T$ supported on the primes of $\cP$.
This multiplier is $(1+o(1))/V$ by Rankin's bound with exponent
$L^{-\vt}$, as in \eqref{eq:rankin}. Each product $nu$ occurs
at most once since $P(n)=1$. By \eqref{eq:delta} the resulting
sum is bounded by the unrestricted harmonic sum of $\Delta_j$
up to $T^2$, which is $O(L^{1+o(1)})$ by partial summation.
This proves \eqref{eq:harmV}.

For \eqref{eq:hen} apply the new Theorem~5 of Henriot
\cite[p.~377]{HE} with the notation of \cite{Henriot} to
the two primitive linear polynomials $n,Cn-A_1$. Their product
has height $O(x+L^B)$. Take the height exponent sufficiently
small in terms of $\eta_1$, and the length exponent strictly
less than $1/2$. Condition (2.10) of \cite{Henriot} holds for
the product of the two weights for any fixed sufficiently
small growth exponent, by \eqref{eq:delta},
$P(bn)\le P(n)$ and the usual divisor bounds. These choices
are uniform in $\cP,C,A_1$.

Here are the factors from that theorem. The product over
$2<p\le T$ is $\prod(1-\rho(p)/p)$, where $\rho(p)$ counts
roots of $n(Cn-A_1)$ modulo $p$. There are two roots off
$CA_1$ and one at primes dividing $CA_1$. The product is
$\ll L^{-2+o(1)}$ since $|CA_1|/\vp(|CA_1|)\ll L^{o(1)}$.
In the remaining sum the local density for powers $p^i,p^j$
is at most $p^{-\max(i,j)}$ by the linear congruences, including
when one congruence is impossible. It vanishes for $i,j>0$
unless $p\mid A_1$. The extra conditions (0.1) of \cite{HE}
can only reduce the density. Separate the primes dividing
$2A_1$ by \eqref{eq:delta}. For weights of indices $j_1,j_2$
their cost per prime is at most
\[
       \sum_{i,j\ge0}d_{j_1}(p^i)d_{j_2}(p^j)p^{-\max(i,j)}
                    =1+O_{j_1,j_2}(1/p).
\]
Their product is $L^{o(1)}$. The other two sums are bounded
independently by \eqref{eq:harmV} after relaxing the product
restriction to two separate upper bounds $T$. Multiplication
gives \eqref{eq:hen}.
\end{proof}

\subsect{Two complete divisor functions}
Take $A=d_{\ba}$ and $B_1=d_{\bb}$, with lists of lengths
$k,l\ge2$, on common translated intervals $I,I+h$ with
$I\subset(x,2x]$. For the density, for each fixed choice of
omissions, the remaining divisors $d,e$ must avoid $\cP$.
At $p\in\cP$ outside $de$, the two distinct excluded residues
of $U$ modulo $p$ cost a factor $1-2/p$, since $p>|h|$.
Their product is $\ll V^2$. The remaining compatibility
factor satisfies
\[
       (d,e)\ind_{(d,e)\mid h}\le
                    \sum_{\substack{g\mid h\\g\mid(d,e)}} g .
\]
In each harmonic sum on multiples of $g$ use
$d_j(gm)\le d_j(g)d_j(m)$, and note $(g,\prod_{p\in\cP}p)=1$.
Since $\sum_{g\mid h}d_{k-1}(g)d_{l-1}(g)/g\ll L^{o(1)}$,
the absolute density contribution is bounded by
\[
                  \ll x L^{k+l-2+o(1)}V^{k+l}.
\]
Here we used \eqref{eq:maxcoef} and \eqref{eq:harmV}
for $d_{k-1},d_{l-1}$. On the integers,
$|d_{\ba}|\ll d_k$, $|d_{\bb}|\ll d_l$ on the relevant ranges.
Apply \eqref{eq:hen} with $C=1,A_1=-h$ and weights $d_k,d_l$
on the full dyadic interval to obtain the same upper bound. Combining
with Proposition~\ref{pr:split} and taking
$(k+l)(1/2-\sigma)<\eps/2$ proves
\begin{equation}\label{eq:complete}
 \sum_{n\in I}d_{\ba}(n)d_{\bb}(n+h)
  =\cM_h(d_{\ba}\ind_I,d_{\bb}\ind_{I+h})
        +O(x L^{(k+l)/2-2+\eps}).
\end{equation}
We will return to this integral in Section~\ref{sec:exponents}.

\subsect{Moving a phase before the comparison}
We record a useful strengthening of \eqref{eq:complete}.
Let $k_0=\max(k,l)$ and take $\eta=1/(5k_0)$ for the two
complete divisor functions. With the same restriction on the
real parts, \eqref{eq:complete} remains valid for
\begin{equation}\label{eq:tall}
             |\Im\alpha_i|,\ |\Im\beta_j|\le W=x^{1/(20k_0)}.
\end{equation}
To see this, fix the position of the largest factor on the
side being projected, whose argument we denote by $w'$.
For an exponent $s+\li t$ in that position write
\[
  (w'/d)^{-s-\li t}=(w'/d)^{-s}d^{\li t}(w')^{-\li t}.
\]
The last phase is common to all indices of this position,
also after the avoidance expansion. The coefficients with
this phase removed satisfy the original variation bounds.
Multiplication by the common phase commutes with $P_R$ at
positive arguments. In the sums against the marks use
\[
       (w')^{-\li t}=b^{-\li t}u^{-\li t}
                       +O_B(WL^B/x),\qquad w'=bu-\nu .
\]
This change costs $O(W L^{O(1)})$ in each of the original
and projected sums, by the absolute divisor bounds of
Section~\ref{sec:selection}. The two new phases are allowed
in $\xi$ and $\gamma$. On the side supplying the marks we
use multiplicativity on the full integer as before. In
particular, we have not fixed a largest factor on that side.

Restore the common phase after the comparison. When both sides
are expanded in divisors, each variation norm can now cost
an additional $O(W)$. This affects only the direct count for
small indices and the periodic summation following projection,
with errors $O(x^{1-\eta+o(1)}W^2)$ and
$O(x^{1-2\eta+o(1)}W^2)$, respectively. Both save a power of
$x$. The tail of the Ramanujan series, the estimates of
moments and the simultaneous failures use only absolute sizes
and are unchanged. This proves the strengthening.

\subsect{An estimate for each modulus}
For $A=d_k$ or $W$, let $U_q(A,J,a)$ be the difference
between the count in class $a$ and $R_q(A,J)$ after removing
the terms with two failures from both. The tested integers
are $w$ or $w/m$ on the first side, and $t=(w-a)/q$ on the
other. For any prescribed $H$ we have, with the corresponding
choice of $K$,
\begin{equation}\label{eq:Uq}
       \sum_{q\sh Q}^*\sup_J |U_q(A,J,a)|\ll_H xL^{-H}.
\end{equation}
Indeed, choose a phase and an interval in \eqref{eq:progweight}
for each modulus to approach the supremum. Apply
Proposition~\ref{pr:split} to the two terms with selection.
Here $J$ is restricted to the fixed product range, which may
be any fixed interval of sizes comparable to $x$.

For $d_k$ and a fixed $q$ coprime to $a$ we bound the removed
terms, for $J\subset(x,2x]$ with $|J|\ge xL^{-B}$, by
\begin{equation}\label{eq:each}
         \ll (|J|/q)L^{k-1+o(1)} V^{k+1}
\end{equation}
on each side, including the $L^{o(1)}$ choices of omissions.
Indeed the density at fixed $d,q$ has two exclusions per
prime of $\cP$ outside $dq$. Primes in $\cP$ dividing an
integer $\ll x^2$ have reciprocal sum $O(L/f)$, so omitting
them in this product is harmless. The remaining divisors
$d$ avoid $\cP$ and their harmonic sum with weight
$d_{k-1}(d)$ costs $\ll L^{k-1} V^{k-1}$. On the integers apply
\eqref{eq:hen} to $t,qt+a$ with weights $1,d_k$. The interval for
$t$ starts at $T\asymp x/q$ and has length $|J|/q\gg T L^{-B}$,
so it can be split into a bounded number of intervals in the
range of the lemma. This proves \eqref{eq:each}. For shorter
$J$ we may use the whole interval $(x,2x]$ by positivity, with
$x$ replacing $|J|$.

\begin{proof}[Proof of Theorem~\ref{th:avg}]
Use \eqref{eq:Uq} summed over all $1\le |a|\le L^B$, taking
$H$ larger by $B+2$ than the desired saving. The bound
\eqref{eq:each} with $|J|$ replaced by $x$ holds uniformly for
each $q$ and each $a$, so it may be maximized before summing.
Together with \eqref{eq:reference}, this gives
$x L^{k-1+o(1)} V^{k+1}+O_H(xL^{B-H})$.
Choose $(k+1)(1/2-\sigma)<\eps/2$ to obtain \eqref{eq:avg}.
\end{proof}

\section{Selecting primes in the modulus}\label{sec:dyads}

\begin{proof}[Proof of Theorem~\ref{th:box}]
Write
\[
           w=m y_1\cdots y_k=qt+a,\qquad
           H_\lambda=\sum_{m\sh M}\frac{|\lambda_m|}m .
\]
Apply \eqref{eq:reference} and \eqref{eq:Uq} with $A=W$.
The two simultaneous failures leave the following problem.
For each of $L^{o(1)}$ choices of $\cP$, all $y_i$ and $t$
avoid $\cP$. We must bound the corresponding positive sums
on the integers and in the density by
\begin{equation}\label{eq:dyadgoal}
                  \ll x H_\lambda V^{k+1}L^{o(1)}+xL^{-D-2}.
\end{equation}
We keep $w\in(x,2x]$ and the dyadic conditions, replace
$\lambda_m$ by $|\lambda_m|$, and drop other size conditions
and the phases on the moduli. We may drop $(q,a)=1$ as well.
We have $Q>x^\eta$ by Section~\ref{sec:averages}.

\subsect{Density with $q$ as divisor}
Fix $m,y_2,\ldots,y_k$ and put $d=m y_2\cdots y_k$.
At given $d,q$ the compatibility factor $(d,q)\ind_{(d,q)\mid a}$
in the numerator of the density is bounded by
$\sum_{g\mid a,\ g\mid d,\ g\mid q}g$. The exclusions on
$y_1,t$ outside the primes of $dq$ give a factor $\ll V^2$.
For each $g\mid a$ the harmonic sum over $q\sh Q$ divisible
by $g$ costs $O(1/g)$. Thus the total extra factor is
$O(\tau(|a|))=L^{o(1)}$. The harmonic sums on $y_2,\ldots,y_k$
contribute $\ll V^{k-1}$ by \eqref{eq:freeV}, and the one on
$m$ gives $H_\lambda$. This proves \eqref{eq:dyadgoal} for
the density.

\subsect{The integers for which $q$ supplies marks}
After taking absolute values, the weight on $q$ is only its
dyadic restriction. We can now use the primes of $q$.
First take the terms in which $q$ occupies at least $K$ of
the remaining bands. Write the divisor representation for the
second side with $t\asymp x/Q$ as divisor and $q$ as free
factor. The weight on $t$ is $P_{\cP}(t)$, and the condition
$q\sh Q$ is a size interval at fixed $t$. This is of the
form \eqref{eq:progweight}, with a bounded number of dyadic
pieces and the size exponent decreased if necessary.
Select on $q$ from the remaining bands. The first side
still imposes $P_{\cP}(w/m)=1$. Proposition~\ref{pr:split}
for the term with selection on the second side now gives
the density for this choice of $t$ as divisor with error
$O(xL^{-D-2})$.

In this new density drop the selection requirement on the
quotient. The avoidance on $y_1$ gives $\ll V$ off the
primes of $dt$. For the compatibility factor use, for $g\mid a$,
\[
       \sum_{\substack{t\asymp x/Q\\g\mid t}}\frac{P_{\cP}(t)}t
                                   \ll V/g
\]
by \eqref{eq:freeV}, since $x/(Qg)$ exceeds a fixed power of
$x$ and $P_{\cP}(g)=1$. Together with the other $k-1$ factors
this gives \eqref{eq:dyadgoal}. We have used a new density
only to bound a positive sum. Equality of the two densities
is unnecessary.

\subsect{The integers for which $q$ also fails}
We can omit fewer than $K$ further bands, at a cost of
$L^{o(1)}$ choices, so that now the whole product $qt=w-a$
avoids the remaining set $\cP$. We keep $V$ for the updated
product, still satisfying \eqref{eq:V}. The number of possible
$q$ at given $w$ is at most $\Delta_2(w-a)$ since $\log 2<1$.
Fix $m,y_2,\ldots,y_k$ as above and put $g=(d,a)$,
$C=d/g$, $A_1=a/g$. Then $g\le L^B$ and $P_{\cP}(g)=1$.
The number of choices of $y_1,q,t$ is at most
\[
       \tau(g)\sum_{n\sh Y_1}P_{\cP}(n)
                 (P_{\cP}\Delta_2)(Cn-A_1)
                \ll Y_1 V^2 L^{o(1)}
\]
by \eqref{eq:delta} and \eqref{eq:hen}. Since $Y_1\ll x/d$,
summing over the remaining factors by \eqref{eq:freeV} proves
\eqref{eq:dyadgoal}. Taking $(k+1)(1/2-\sigma)<\eps/2$ and
$H>D+2$ in \eqref{eq:Uq} proves the theorem.
\end{proof}

\section{Choosing the exceptional moduli}\label{sec:exception}

\begin{proof}[Proof of Theorem~\ref{th:almost}]
We first bound the terms removed in defining $U_q$.
For $d_k$ and $|J|\ge x L^{-B}$ we have \eqref{eq:each}.
The mean over reduced classes satisfies
\begin{equation}\label{eq:lower}
  \frac1{\vp(q)}\sum_{\substack{n\in J\\(n,q)=1}}d_k(n)
       \gg \frac{|J|}q L^{k-1}\left(\frac{\vp(q)}q\right)^{k-1}.
\end{equation}
Indeed restrict the first $k-1$ factors to $n_i\le Z_0$
with $Z_0=x^{1/(2(k-1))}$. The final factor runs through an
interval of length at least $x^{1/2}L^{-B}$, on which the
proportion of integers coprime to $q$ is $\gg\vp(q)/q$ by
M\"obius inversion. The first factors use
\[
       \sum_{\substack{n\le Z_0\\(n,q)=1}}\frac1n
            \ge\frac{\vp(q)}q\sum_{n\le Z_0}\frac1n
\]
by separating the part of each integer supported on primes
of $q$. Since $q/\vp(q)\ll L^{o(1)}$, the relative contribution
in \eqref{eq:each} is $O(L^{-(k+1)/2+\eps})$ on choosing
$(k+1)(1/2-\sigma)<\eps/3$.

For a fixed box in \eqref{eq:almostbox} take $m=1$ in $W$.
Enlarge the ambient product interval to a fixed range
comparable to $x$ containing all these products. In the
density with $q$ fixed we have the two exclusions for
$y_1,t$ and the $k-1$ harmonic sums as in
Section~\ref{sec:dyads}. For $(q,a)=1$ this gives
$O((x/q)V^{k+1}L^{o(1)})$.
On the integers at given $t$, the number of lists of factors
of $qt+a$ is at most $\Delta_k(qt+a)$. Hence the terms with
both failures are
\[
 \ll L^{o(1)}\sum_{t\asymp x/q}P_{\cP}(t)
                         (P_{\cP}\Delta_k)(qt+a)
 \ll (x/q)V^2 L^{o(1)}
\]
with a maximum over the $L^{o(1)}$ possible $\cP$ understood
in the first bound. We used \eqref{eq:hen} on a bounded number
of dyadic intervals. This saves $L^{1-\eps}$ for each $q$.
It is less than the saving in \eqref{eq:box}, where the
summation over $q$ allowed a further selection.

The mean over units in \eqref{eq:reference} for this box is
\begin{equation}\label{eq:vol}
       \frac{\operatorname{vol}(\cB)}q
                 \left(\frac{\vp(q)}q\right)^{k-1}
                           +O(x^{1-\delta+o(1)}/q).
\end{equation}
To see this, replace one sum at a time in the count of tuples
coprime to $q$ by its integral with density $\vp(q)/q$,
then divide by $\vp(q)$. The one-dimensional sections are
intervals, with rounding error at most $\tau(q)$ in each
replacement. The other coordinates have total volume or count
$\ll x^{1-\delta}$.

\subsect{Simultaneity}
For each fixed box and for $d_k$, the number of reduced
instances at a fixed $a$ with
$\sup_J|U_q|>(x/q)L^{-H_0}$ is $O(Q L^{H_0-H})$ by
\eqref{eq:Uq}. To treat all boxes, split each factor interval
at powers of two into at most two pieces. Their dyadic scales
are $\ge x^\delta/2$, so the preceding arguments apply with
a slightly smaller fixed exponent. Subdivide each such dyadic
interval into $\lceil L^4\rceil$ equal parts. There are
$O_k(L^{9k})$ grid boxes, including the choices of dyadic scales,
with product scales comparable to $x$. Take
\[
          H_0>B+k+4,\qquad H>H_0+A+B+9k+3 .
\]
Use the union over these boxes, $d_k$, and $1\le |a|\le L^B$
of the exceptional sets just obtained. Its size is
$O_A(QL^{-A})$. The range $Q\le x^\eta$ needs no exceptions
by direct counting as in Section~\ref{sec:averages}.

For each remaining modulus, sandwich any given box between
inner and outer grid boxes on every piece, keeping the product
interval $J$. Use half-open dyadic cells and, if necessary,
one extra subdivision at an endpoint to accommodate equality.
The inner box may be empty. The total difference of the
volumes is $O_k(xL^{-4})$. Positivity and \eqref{eq:vol}
prove \eqref{eq:almostbox}. For $d_k$ use \eqref{eq:lower}
together with \eqref{eq:each} and \eqref{eq:reference}
to obtain \eqref{eq:almost}. The supremum over $J$ was
already taken in \eqref{eq:Uq}.
\end{proof}

\section{Separate complex powers on the factors}\label{sec:exponents}

Fix $k,l\ge2$, put $k_0=\max(k,l)$ and $W_0=2x^{1/(100k_0)}$.
Let $\ba,\bb$ have lengths $k,l$, with
\begin{equation}\label{eq:range}
      |\Re\alpha_i|,\ |\Re\beta_j|\le B/L,\qquad
             |\Im\alpha_i|,\ |\Im\beta_j|\le W_0/2.
\end{equation}
Use $d_{\ba},d_{\bb}$ of Section~\ref{sec:averages}. Define
\begin{align}
 Z_{\ba}(s)&=\prod_{i=1}^k\zeta(s+\alpha_i),\qquad
 Z_{\ba}(s)G_{\ba}(q,s)=
       \sum_{n\ge1}\frac{d_{\ba}(n)c_q(n)}{n^s\vp(q)}
                \quad(\Re s>1+B/L).\label{eq:Ggeneral}
\end{align}
Let $\Gamma_{\ba}$ be the positively oriented boundary of
the union of the disks centered at $1-\alpha_i$ of a common
radius between $1/L$ and $2/L$. Choose the radius to avoid
tangencies between distinct circles. The boundary includes
inner components with their induced orientation. We make the
corresponding definitions for $\bb$.

\begin{thm}\label{th:complex}
Uniformly in \eqref{eq:range} and for $1\le |h|\le L^B$,
\begin{align}
 &\sum_{\substack{1\le n\le x\\n+h\ge1}}
                d_{\ba}(n)d_{\bb}(n+h) \notag\\
 &\quad=\frac1{(2\pi\li)^2}
       \int_{\Gamma_{\ba}}\int_{\Gamma_{\bb}}
          \frac{x^{s+t-1}Z_{\ba}(s)Z_{\bb}(t)}{s+t-1}
           \sum_{q\ge1}c_q(h)G_{\ba}(q,s)G_{\bb}(q,t)
                                   \dd t\dd s \notag\\
 &\qquad\quad +O_{k,l,B,\eps}\big(xL^{(k+l)/2-2+\eps}\big).
                                                   \label{eq:complex}
\end{align}
Coincidences within either list are allowed. The same
absolute error holds on applying any fixed product of the
operators $-L^{-1}\partial_{\alpha_i}$ and
$-L^{-1}\partial_{\beta_j}$ to the sum and to the integral.
The implied constant can then also depend on the orders.
\end{thm}

For example, the derivatives put powers of $\log n_i/L$
on the factors of $n$. The estimate is intended to separate
lower-order terms near zero. For general imaginary parts the
integral can itself be smaller than the error.

\subsect{Local polynomials}
The function $G_{\ba}(q,s)$ is multiplicative in $q$ by the
Euler product in \eqref{eq:Ggeneral}. At $p$, put $u=p^{-s}$ and
\[
  T_j=1-\prod_i(1-p^{-\alpha_i}u)
                      \sum_{0\le e<j} d_{\ba}(p^e)u^e .
\]
Then $T_0=1$, and $T_j$ starts in degree at least $j$ and ends
in degree at most $j+k-1$ for $j\ge1$. Since the normalized
Ramanujan sum at $p^\nu$ takes the values $0,-1/(p-1),1$
at valuations below, equal to, and above $\nu-1$, we have
\begin{equation}\label{eq:local}
              G_{\ba}(p^\nu,s)=\frac{pT_\nu-T_{\nu-1}}{p-1}
                          \qquad(\nu\ge1).
\end{equation}
Coefficients of $T_j$ are
$\ll_k(j+1)^{O_k(1)}p^{B(j+k)/L}$, and the term of degree
$\nu-1$ in \eqref{eq:local} has an extra factor $O(1/p)$.
Consequently
\begin{align}
 G_{\ba}(q,s)&=\sum_{d\mid q^k}\frac{g_{\ba,q}(d)}{d^s},
 &\sum_d|g_{\ba,q}(d)|&\ll_k \tau(q)^{O_k(1)}q^{O_k(B/L)},\label{eq:gcoeff}\\
 |G_{\ba}(q,s)|&\ll_k\tau(q)^{O_k(1)}q^{-1+O_k((1+B)/L)}
                  &&(s\in\Gamma_{\ba}). \label{eq:gsize}
\end{align}
For the unshifted factors the same calculation at $1+z$
with $|\Re z|\le1/4$ gives
$G_k(q,1+z)\ll_k\tau(q)^{O_k(1)}q^{-1+|\Re z|}$.
This proves the local normal convergence used in \eqref{eq:Hfun},
since $|c_q(h)|\le |h|$. The series in \eqref{eq:complex}
also converges normally in a neighborhood of the contours
and their interiors for large $x$.

Each contour has length at most $4\pi k/L$ or $4\pi l/L$.
Each zeta factor on the appropriate contour is $O_B(L)$ by
summation up to $x$ with the integral tail and the first
Euler summation remainder. Indeed the distance to its pole
is at least $1/L$, the real part is $1+O_B(1/L)$ and the
height is $O(W_0)$, so the first summation remainder is
$O_B((1+W_0)x^{-1+O_B(1/L)})$. These bounds avoid dependence on
the distances between poles in a list.

\section{From the joint density to two contour integrals}
\label{sec:conversion}

\begin{proof}[Proof of Theorem~\ref{th:complex}]
Work on $I\subset(X,2X]$ with $x^{1/2}\le X\le x$.
We prove the estimate even for imaginary parts up to $W_0$,
to leave room for differentiation. Formula \eqref{eq:complete}
with \eqref{eq:tall} applies at scale $X$, since
$W_0\le X^{1/(20k_0)}$ for large $x$. Increase the fixed
parameter $B$ if necessary, since $\log X\asymp L$.
In this section the coefficients $\lambda_d(y)$ use the first
largest factor for $d_{\ba}$ without the interval cut on $I$.
For $X/2\le y\le 3X$ put
\[
 A_{\ba,q}(y)=\sum_{d:\,q\mid d}\frac{\lambda_d(y)}d,\qquad
 B_{\ba,q}(y)=\frac1{2\pi\li}\int_{\Gamma_{\ba}}
                      Z_{\ba}(s)G_{\ba}(q,s)y^{s-1}\dd s .
\]
Use the analogous definitions for $\bb$. By \eqref{eq:crt}
the density in \eqref{eq:complete} is
\begin{equation}\label{eq:AA}
           \int_I\sum_{q\ge1}c_q(h)
                      A_{\ba,q}(y) A_{\bb,q}(y+h)\dd y .
\end{equation}
For each fixed $\gamma>0$ the two functions $A_{\ba,q},B_{\ba,q}$
have supremum norms $\ll_\gamma q^{-1+\gamma}L^{O(1)}$
and total variations $\ll_\gamma W_0 q^{-1+\gamma}L^{O(1)}$
on $[X/2,3X]$. For the first function, sum
\eqref{eq:maxcoef} over multiples of $q$, with $W_0$
in place of $L^B$ in the variation bound. For the second, use \eqref{eq:gsize} and differentiate
under the integral, with the additional factor $(s-1)/y$.
The derivative itself is $\ll_\gamma W_0 q^{-1+\gamma}L^{O(1)}/X$.

\subsect{Periodic averaging for the largest factor}
For each interval $J\subset[X/2,3X]$,
\begin{equation}\label{eq:period}
 \int_J A_{\ba,q}(y)\dd y
     =\sum_{n\in J}d_{\ba}(n)\frac{c_q(n)}{\vp(q)}
                  +O(W_0 qX^{1-1/k}L^{O(1)}).
\end{equation}
For each list with product $d$ away from the first largest
factor, that last variable, say $m$, runs over an interval.
The mean of $c_q(dm)/\vp(q)$ over a period in $m$ equals
$\ind_{q\mid d}$ by summing the characters first.
The interval error is $O(q)$ before inserting the powers,
whose variation costs $O_B(1+W_0)$.
The change $y=dm$ gives the factor $1/d$, and
$d\le(3X)^{1-1/k}$. The first-maximum convention takes care
of ties also at the endpoints.

\subsect{A one-variable estimate}
Write $U=x^{1/(10k_0)}$ and $\xi=1/(20k_0)$. In particular
$W_0=o(U)$.
Uniformly for $X^{9/10}\ll H\ll x$ we have
\begin{equation}\label{eq:one}
    \sum_{n\le H}d_{\ba}(n)=
     \frac1{2\pi\li}\int_{\Gamma_{\ba}} Z_{\ba}(s)
                                   \frac{H^s}s\dd s+O(Hx^{-\xi}).
\end{equation}
For a proof take a half-integer endpoint first. Perron
truncation on the line $1+(B+1)/L$ at height $U$ costs
$O(Hx^{o(1)}/U+x^{o(1)})$. Near $H$ use the pointwise divisor
bound and sum the reciprocal distances to the endpoint.
Off $[H/2,2H]$ use absolute convergence, bounded by
$\zeta(1+1/L)^k$ on the initial line. Move to $\Re s=3/4$.
On the horizontals and the left edge, for $\sigma'=\Re s$,
\[
           |\zeta(s+\alpha_i)|\ll_B L U^{(1-\sigma')_+}.
\]
This follows by Euler summation up to $3U$, since the shifted
poles are separated from these sides and $U^{B/L}=O_B(1)$.
The vertical integral costs
$O(H^{3/4}U^{k/4}L^{O(1)})$ and the horizontals
$O((H/U)L^{O(1)})$ since $U^k\le x^{1/10}\ll H$.
The enclosed poles give the contour in \eqref{eq:one}.
A change of the endpoint by at most one costs $x^{o(1)}$
in the sum and $L^{O(1)}$ in the contour integral.
These errors give \eqref{eq:one}.

For $q\le X^\xi$ the indices in \eqref{eq:gcoeff} satisfy
$d\le X^{1/20}$. Apply \eqref{eq:one} to the endpoints of
$J/d$ in the convolution from \eqref{eq:Ggeneral} and
\eqref{eq:gcoeff}. Together with \eqref{eq:period} this gives
\begin{align}
  \int_J (A_{\ba,q}-B_{\ba,q})(y)\dd y
       &\ll W_0 qX^{1-1/k}L^{O(1)}
                + Xx^{-\xi}\tau(q)^{O_k(1)} . \label{eq:primitive}
\end{align}

\subsect{The product}
Replace the two $A$'s in \eqref{eq:AA} successively by the
two $B$'s. For $q\le X^\xi$ use \eqref{eq:primitive} by partial
summation, with the other factor as a weight. Since
$|c_q(h)|\le L^B$, the error is bounded, for any fixed small
$\gamma>0$, by
\[
          \ll_\gamma L^{O(1)}
          \left(W_0^2 X^{1-1/k_0+\xi(1+\gamma)}
                        +W_0 X x^{-\xi}X^{2\gamma\xi}\right).
\]
The two tails over $q>X^\xi$ are
$O_\gamma(X^{1-\xi(1-2\gamma)}L^{O(1)})$ by the supremum
bounds. Finally replace $B_{\bb,q}(y+h)$ by $B_{\bb,q}(y)$
using the derivative bound, at total cost $W_0L^{O(1)}$.
Since $W_0=2x^{\xi/5}\le2X^{2\xi/5}$, choosing
$\gamma<1/10$ gives, for some $c_0>0$,
\[
  \cM_h(d_{\ba}\ind_I,d_{\bb}\ind_{I+h})
      =\int_I\sum_q c_q(h)B_{\ba,q}(y)B_{\bb,q}(y)\dd y
                                      +O(X^{1-c_0}).
\]
Only the conversion of the density has a power saving.

Sum \eqref{eq:complete} over dyadic pieces down to size
$\sqrt x$. Below that scale the original sum costs
$x^{1/2+o(1)}$ by the divisor bound. The last integral extends
to zero at the same cost by \eqref{eq:gsize} and
$\Re(s+t-1)\ge1-O_B(1/L)$. Absolute convergence allows
termwise integration, with
$\int_0^x y^{s+t-2}\dd y=x^{s+t-1}/(s+t-1)$.
This proves \eqref{eq:complex}.

The integral is holomorphic locally in all exponents, since
one can keep common enclosing contours in a neighborhood of
any given lists. The error, as a difference, is therefore
holomorphic as well. Apply Cauchy's formula in each exponent
on circles of radius $1/L$, with $B$ increased by a fixed
amount in the estimate and imaginary parts still at most $W_0$. The normalizing $1/L$ per derivative
cancels the cost of the radius. This proves the last assertion.
\end{proof}

\section{Residues and the predicted polynomial}\label{sec:residues}

\begin{proof}[Proof of Theorem~\ref{th:poly}]
At $\ba=\bb=0$, substitute $s=1+z$, $t=1+w$ in
\eqref{eq:complex}. Taking residues at $z=w=0$ gives precisely
\eqref{eq:Hfun}--\eqref{eq:Pmain}. The coefficient of the
highest possible degree $k+l-2$ is
\begin{equation}\label{eq:lead}
 \frac1{(k-1)!(l-1)!}\prod_p
       \left(\sum_{\nu\ge0}c_{p^\nu}(h)
                    G_k(p^\nu,1)G_l(p^\nu,1)\right).
\end{equation}
Each local sum equals
\[
  (1-1/p)^{k+l-2}\int_{\Z_p}
        d_k(p^{v_p(u)})d_l(p^{v_p(u+h)})\dd u
\]
for Haar probability measure. Indeed the Fourier coefficient
of $(1-1/p)^{k-1}d_k(p^{v_p(u)})$ at any character of conductor
$p^\nu$ is $G_k(p^\nu,1)$, by averaging over the units at
each valuation in \eqref{eq:Gintro}. These functions are square
integrable. Summing the shifted characters of the given conductor
gives $c_{p^\nu}(h)$. Each local sum is positive, and the product
converges absolutely. This proves the claimed degree, and also
identifies the leading constant in the local form of \cite{Walsh}.
Expanding the exponential in \eqref{eq:Pmain} gives
\eqref{eq:three} by symmetry.
\end{proof}

\subsect{Comparison with Ng and Thom}
For the unshifted $d_k$, the function $\sigma_k(p^j,s)$
in \cite[(1.21)--(1.22)]{NT} equals $p^{js}T_j$. At $q=p^\nu$ their
definition \cite[(2.11)]{NT} of $G_k$ becomes
\[
 \sigma_k(p^\nu,s)
      -\frac{p^s}{p-1}
         \left(\sigma_k(p^{\nu-1},s)-p^{-s}\sigma_k(p^\nu,s)\right).
\]
Thus their $G_k$ is $q^s G_k(q,s)$ in our notation by
\eqref{eq:local}. The series in \eqref{eq:Hfun} is the
one in \cite[(2.17)--(2.18)]{NT}. For positive $h$ this
gives their polynomial integrand (2.23), with both logarithms
evaluated at the same size, in place of (2.22) in their
conjectural formula (2.37). The factor
$(1+z+w)^{-1}$ comes from the integral in the preceding
section. Replacing $y+h$ by $y$ in this calculation changes
the integrated expression by at most a power of $L$.

\subsect{Comparison for distinct exponents}
Let $h=1$ and suppose that the entries within each list
are distinct. At $s=1-\alpha_i,t=1-\beta_j$ put
\[
  A_p=\prod_{r\ne i}(1-p^{-1-\alpha_r+\alpha_i}),\qquad
  B_p=\prod_{r\ne j}(1-p^{-1-\beta_r+\beta_j}).
\]
Since $c_q(1)=\mu(q)$ and \eqref{eq:local} gives
$G_{\ba}(p,1-\alpha_i)=1-A_p$, the local factor of the series is
\[
              1-(1-A_p)(1-B_p)
                       =A_p\{1+B_p(A_p^{-1}-1)\}.
\]
For $k=l=3,i=3$, write $z_r=(p^{1+\alpha_r-\alpha_3}-1)^{-1}$
for $r=1,2$. Then $A_p^{-1}-1=z_1+z_2+z_1z_2$. This gives
\cite[(1.7)]{HV} at $(0,0)$ and hence their (1.10) by summing
the nine residues. The contour form \eqref{eq:complex} keeps
the main term regular as the shifts coalesce.

\subsect{Numerical example}
When $k=l=3$, $h=1$, the product in \eqref{eq:lead} before
the factorials is $\prod_p(1-(2/p-1/p^2)^2)$.
To obtain the approximate coefficients in \eqref{eq:three}
one can differentiate the logarithm of the product using
\[
            G_3(p,1+z)=1-\frac{(1-p^{-1-z})^3}{1-p^{-1}}.
\]
The accompanying calculation treats small primes directly
and expands the tail in powers of $1/p$, evaluating the
prime sums and their first two derivatives via
$\sum_p p^{-s}=\sum_{m\ge1}\mu(m)\log\zeta(ms)/m$ for
$\Re s>1$. Two choices of truncations agree with the figures
quoted in Section~\ref{sec:terms}. These are numerical checks.
The proof uses the formulas for the coefficients.

\subsect{Acknowledgment}
I thank Runbo Li for suggesting the question of the distribution
of products of primes in a fixed residue class beyond the
square-root level. This motivated the investigation of products
of intervals in Section~\ref{sec:classes}.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical investigation, proofs, drafting, literature
search, internal reviews, programming and formalization.
No part is claimed to have been verified and understood by a human.
The file \texttt{Projection.lean} uses Lean~4.35.0 and Mathlib
\href{https://github.com/leanprover-community/mathlib4/tree/56a005855ea17e0b0958f73ec801ae140b0a1679}{\texttt{56a005855ea1}}.
It proves, for finite commutative rings with a primitive additive
character, the same-modulus case of \eqref{eq:periodic}
(\texttt{shifted\_square}), the identity \eqref{eq:mixed}
(\texttt{mixed}) and the free-variable mean
(\texttt{period}), among other finite steps.
The program \texttt{projection\_checks.py} tests finite examples
of the Ramanujan sum identities and computes the three numerical
coefficients of Section~\ref{sec:terms}. These checks do not
cover the analytic estimates or the full theorems.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10pt}{12.4pt}\selectfont

\endgroup


\begin{thebibliography}{99}
\setlength{\itemsep}{3.5pt plus 0.3pt}
\setlength{\parskip}{0pt}\raggedright

\bibitem{Drappeau}
S.~Drappeau, \emph{Sums of Kloosterman sums in arithmetic
progressions, and the error term in the dispersion method},
Proc. Lond. Math. Soc. \textbf{114} (2017), 684--732.
\doi{10.1112/plms.12022}. Cited version \arp{1504.05549v4}.

\bibitem{FKM3}
\'E.~Fouvry, E.~Kowalski and Ph.~Michel,
\emph{On the exponent of distribution of the ternary divisor function},
Mathematika \textbf{61} (2015), 121--144.
\doi{10.1112/S0025579314000096}. Cited version \arp{1304.3199v2}.

\bibitem{GM}
L.~Grimmelt and J.~Merikoski, \emph{The divisor function along
arithmetic progressions and binary cubic polynomials},
\arp{2508.17979v2}.

\bibitem{HT}
R.~R.~Hall and G.~Tenenbaum, \emph{The average orders of
Hooley's $\Delta_r$-functions, II}, Compositio Math.
\textbf{60} (1986), 163--186.
\href{https://www.numdam.org/item/CM_1986__60_2_163_0/}{Numdam}.

\bibitem{HV}
A.~Hamieh and D.~N.~T.~Vo, \emph{Additive sums of generalized
shifted ternary divisor functions}, \arp{2610.10966v1}.

\bibitem{Henriot}
K.~Henriot, \emph{Nair--Tenenbaum bounds uniform with respect to the
discriminant}, Math. Proc. Cambridge Philos. Soc.
\textbf{152} (2012), 405--424. \doi{10.1017/S0305004111000752}.
Preprint \arp{1102.1643v1}.

\bibitem{HE}
K.~Henriot, \emph{Nair--Tenenbaum uniform with respect to the
discriminant -- Erratum}, Math. Proc. Cambridge Philos. Soc.
\textbf{157} (2014), 375--377. \doi{10.1017/S0305004114000280}.

\bibitem{HLWW}
G.~Hu, G.~L\"u, Z.~Wang and J.~Wu,
\emph{On the higher-order Titchmarsh divisor problem},
\arp{2611.12756v1}.

\bibitem{Hughes}
S.~D.~Hughes, \emph{Two-point Chowla and multiplicative functions
at shifted primes}, \arp{2612.15815v1}.

\bibitem{KC}
C.~Karalis and R.~Cleveland, \emph{One residue class for almost
all moduli up to $x^{1-\varepsilon}$, and the prime factors of
$N-p$}, version 2, 2026. \doi{10.5281/zenodo.24891561}.

\bibitem{KCM}
C.~Karalis and R.~Cleveland, \emph{Primes $p$ for which $p+2$
is a prime times eight small primes: a bilinear estimate at a
fixed shift with marking primes of polylogarithmic size}.
Zenodo, 2026. \doi{10.5281/zenodo.24891414}.

\bibitem{KCT}
C.~Karalis and R.~Cleveland, \emph{The additive divisor problem
at a target: the equation $x_1\cdots x_k+y_1\cdots y_l=N$},
version 2, 2026. \doi{10.5281/zenodo.24891649}.

\bibitem{Lichtman}
J.~D.~Lichtman, \emph{Improved bounds for the binary Chowla
conjecture}, \arp{2611.28392v1}.

\bibitem{LWW}
G.~L\"u, Z.~Wang and J.~Wu, \emph{On the Hardy--Littlewood--Chowla
conjecture}, \arp{2610.20242v2}.

\bibitem{MRT}
K.~Matom\"aki, M.~Radziwi\l\l\ and T.~Tao,
\emph{Correlations of the von Mangoldt and higher divisor functions
II: divisor correlations in short ranges}, Math. Ann.
\textbf{374} (2019), 793--840.
\doi{10.1007/s00208-018-01801-4}. Cited version \arp{1712.08840v2}.

\bibitem{NT}
N.~Ng and M.~Thom, \emph{Bounds and conjectures for additive
divisor sums}, Funct. Approx. Comment. Math.
\textbf{60} (2019), 97--142.
\doi{10.7169/facm/1735}. Cited version \arp{1609.01411v2}.

\bibitem{Nguyen}
D.~T.~Nguyen, \emph{On correlation of the 3-fold divisor
function with itself}, \arp{2206.05877v2}.

\bibitem{OP}
OpenAI, \emph{The Poisson--Dirichlet law for prime predecessors},
24 September 2026. \doi{10.83295/r6yb-rhj3}.

\bibitem{Topa}
B.~Topacogullari, \emph{The shifted convolution of generalized
divisor functions}, \arp{1605.02364v1}.

\bibitem{Walsh}
M.~N.~Walsh, \emph{Shifted convolutions of divisor functions},
\arp{2610.40439v2}.

\bibitem{WXZ}
F.~Wei, B.~Xue and Y.~Zhang, \emph{General divisor functions in
arithmetic progressions to large moduli}, \arp{1512.01470v1}.
\end{thebibliography}
\end{document}